\documentclass[11pt]{article}

\usepackage{iftex}          % detect engine (pdfTeX vs xetex/luatex e.g. tectonic)
\ifPDFTeX                   % pdfTeX: T1/utf8 + Latin Modern + full protrusion/expansion
  \pdfoutput=1
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
  \usepackage[activate={true,nocompatibility},final]{microtype}
\else                       % xetex/luatex/tectonic: native UTF-8 + protrusion only
  \usepackage{lmodern}
  \usepackage[protrusion=true,final]{microtype}
\fi

\usepackage[margin=1in]{geometry}

\usepackage{authblk}                    % \author[1]{...}\affil[1]{...} for multi-author
\usepackage{amsmath}
\usepackage{amssymb,amsfonts}
\usepackage{mathtools}      % \DeclarePairedDelimiter, \coloneqq, \vcentcolon, ...
\usepackage{bm}             % \bm — bold math symbols, including Greek
\usepackage{nicefrac}
\allowdisplaybreaks         % allow long aligned displays to break across pages

\usepackage{amsthm}
\usepackage{graphicx}
\graphicspath{{figures/}{./}}                       % find images in figures/
\usepackage{booktabs}                               % \toprule \midrule \bottomrule
\usepackage{multirow,makecell,array}
\usepackage[font=small,labelfont=bf]{caption}       % restrained, bold-label captions
\usepackage{subcaption}                             % subfigures (load after caption)
\usepackage{algorithm}
\usepackage{algpseudocode}                          % algorithmicx pseudocode

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}

\usepackage{xcolor}
\definecolor{LinkColor}{rgb}{0.10,0.40,0.75}        % internal references
\definecolor{CiteColor}{rgb}{0.70,0.25,0.20}        % citations
\definecolor{UrlColor} {rgb}{0.20,0.50,0.50}        % external URLs
\definecolor{TodoColor}{rgb}{0.80,0.30,0.10}        % draft notes

\usepackage{tikz}
\usetikzlibrary{positioning,calc,arrows.meta,decorations.pathreplacing}
\definecolor{ShadeBlue}{rgb}{0.88,0.93,0.98}

\usepackage[round,sort&compress]{natbib}

\usepackage{url}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=LinkColor,
  citecolor=CiteColor,
  urlcolor=UrlColor,
  breaklinks=true,
  bookmarksnumbered=true,
}
\usepackage{bookmark}                               % robust PDF bookmarks
\numberwithin{equation}{section}

\newif\ifdraft \draftfalse
\ifdraft
  \usepackage{lineno}\linenumbers
  \newcommand{\todo}[1]{\textcolor{TodoColor}{\textbf{[TODO:}~#1\textbf{]}}}
\else
  \newcommand{\todo}[1]{}                            % notes vanish in final builds
\fi

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}                       % expectation
\let\C\relax \newcommand{\C}{\mathbb{C}}          % complex (\C may be package-claimed)
\renewcommand{\P}{\mathbb{P}}                     % probability (overrides ¶ pilcrow)
\newcommand{\mc}[1]{\mathcal{#1}}                 % \mc{S}, \mc{F} — script sets/families

\newcommand{\eps}{\varepsilon}

\newcommand{\defeq}{\coloneqq}                    % := (from mathtools)

\DeclareMathOperator{\sign}{sign}

\DeclareMathOperator{\rank}{rank}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\{}{\}}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiterX{\inner}[2]{\langle}{\rangle}{#1,#2}   % \inner{u}{v} = <u,v>

\newcommand{\T}{^{\top}}                          % transpose:  \mat{X}\T
\newcommand{\lio}{\lambda}                          % Liouville function
\newcommand{\Hank}{H}                               % Hankel sign matrix H_N
\newcommand{\e}{e}                                  % e(t) = exp(2 pi i t)
\DeclareMathOperator{\disc}{disc}
\newcommand{\discAP}{\disc_{\mathrm{AP}}}
\DeclareMathOperator{\signrank}{sign\text{-}rank}
\newcommand{\ZF}{\mathrm{ZF}}
\newcommand{\Thstar}{\Theta^{*}}
\newcommand{\AP}{\mathrm{AP}}
\newcommand{\Dcc}{D}
\newcommand{\None}{N^{1}}
\newcommand{\Rpub}{R^{\mathrm{pub}}}
\newcommand{\Qent}{Q^{*}}
\newcommand{\Ucc}{U}
\newcommand{\bh}{b}                                 % Baker--Harman--Zhang exponent b(Theta)
\newcommand{\LS}{\textnormal{\textsc{Liouville-Sum}}}
\newcommand{\MS}{\textnormal{\textsc{M\"obius-Sum}}}
\newcommand{\PS}{\textnormal{\textsc{Prime-Sum}}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ftwo}{\mathbb{F}_2}                 % field with two elements

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\usepackage{thm-restate}
\usepackage[capitalise,nameinlink,noabbrev,sort&compress]{cleveref}
\crefname{theorem}{Theorem}{Theorems}          \Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}                \Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}   \Crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures} \Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{fact}{Fact}{Facts}                   \Crefname{fact}{Fact}{Facts}
\crefname{definition}{Definition}{Definitions} \Crefname{definition}{Definition}{Definitions}
\crefname{assumption}{Assumption}{Assumptions} \Crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}          \Crefname{example}{Example}{Examples}
\crefname{problem}{Problem}{Problems}          \Crefname{problem}{Problem}{Problems}
\crefname{remark}{Remark}{Remarks}             \Crefname{remark}{Remark}{Remarks}
\crefname{claim}{Claim}{Claims}                \Crefname{claim}{Claim}{Claims}
\crefname{algorithm}{Algorithm}{Algorithms}    \Crefname{algorithm}{Algorithm}{Algorithms}

\title{The Liouville Function on a Sum:\\[0.3em]
\large Communication Complexity, Discrepancy, and Dirichlet $L$-Functions}
\author{Xiaoyu Li\thanks{E-mail: \texttt{xiaoyulics@gmail.com}.}}
\affil{University of New South Wales}
\date{December 5, 2026}

\hypersetup{pdftitle={The Liouville Function on a Sum: Communication Complexity, Discrepancy, and Dirichlet L-Functions}, pdfauthor={Xiaoyu Li}}

\begin{document}
\maketitle

\begin{abstract}
% --- BEGIN sections/0_abstract.tex ---
Given $n$-bit integers $x, y \in \{0, \dots, 2^n - 1\}$ held by Alice and Bob, how hard is it to evaluate the Liouville
function on their sum, $\lambda(x+y) = (-1)^{\Omega(x+y)}$? Studying this two-party task (\textsc{Liouville-Sum})
reveals a tight two-way interplay among communication complexity, the combinatorial rectangle discrepancy of the
$2^n \times 2^n$ Hankel sign matrix $H_{2^n} = [\lambda(x+y)]$, and the zero-free half-planes of Dirichlet
$L$-functions.

Let $\Theta^{*} \in [1/2, 1]$ be the infimum of all $\Theta$ such that no Dirichlet $L$-function has a zero in the
half-plane $\operatorname{Re} s > \Theta$; the generalized Riemann hypothesis (GRH) for Dirichlet $L$-functions is the
statement $\Theta^{*} = 1/2$ (recently formalized in Lean~4 by Alp\"oge and Claude, 2026; we keep zero-free hypotheses
explicit throughout to isolate the exact analytic dependencies and establish two-way equivalences).
First, if $\Theta^{*} < 1$, then the discrepancy of the $2^n \times 2^n$ Hankel sign matrix $H_{2^n} = [\lambda(x+y)]$
under the uniform distribution is at most $2^{-(\kappa(\Theta^{*}) - o(1)) n}$, where $\kappa(\Theta) = 1 - b(\Theta) > 0$
comes from the Baker--Harman--Zhang bound on exponential sums of the M\"obius function ($\kappa(1/2) = 1/4$ under GRH).
Combined with an elementary Hankel norm bound and Forster's theorem, this yields $\Omega(n)$ lower bounds for bounded-error
randomized, entanglement-assisted quantum, and unbounded-error communication complexities, and $2^{\Omega(n)}$ sign-rank.

Second, we prove a converse: if $\operatorname{disc}(H_{2^n}) \le 2^{-cn}$ for some $0 < c \le 1/2$ and all large $n$,
then no Dirichlet $L$-function has a zero with $\operatorname{Re} s > 1 - c$. Thus $H_{2^n}$ has exponentially small
uniform discrepancy if and only if $\Theta^{*} < 1$; writing $\operatorname{disc}(H_{2^n}) = 2^{-n d_n}$, the rates
satisfy $\kappa(\Theta^{*}) \le \liminf_n d_n \le 1 - \Theta^{*}$ and $\limsup_n d_n \le 1/2$.
On arithmetic rectangles---products of common-modulus progressions inside initial intervals---this sandwich collapses to
an exact identity: $\Theta^{*} = 1 + \limsup_{N \to \infty} (\log \operatorname{disc}_{\mathrm{AP}}(N))/\log N$,
yielding a combinatorial reformulation of GRH. Both the equivalence and the exact formula extend to the M\"obius matrix
$[\mu(x+y)]$ and to character twists $[\chi(x+y)\lambda(x+y)]$.

Third, without any zero-free input, the deterministic communication complexity of \textsc{Liouville-Sum} is $n+1$ (and $n$ for
one-sided output, resolving an open problem of Shparlinski, 2007). While this deterministic bound uses only the parity
rule $\lambda(2m) = -\lambda(m)$, we construct completely multiplicative $2$-alternating ``character-pretentious''
functions $g_q(x+y)$ whose deterministic complexity is $n+1$ yet whose randomized complexity is $O(\log n)$, showing
why randomized hardness must exclude correlation with Dirichlet characters. Finally, for the companion problem
\textsc{Prime-Sum} (``is $x+y$ prime?''), we prove directly via the large sieve that the bounded-error randomized
complexity is $\Omega(n/\log n)$, while the $1$-nondeterministic and deterministic complexities are $n - O(\log n)$.

% --- END sections/0_abstract.tex ---
\end{abstract}

% --- BEGIN sections/1_intro.tex ---
\section{Introduction}\label{sec:intro}

A central theme of multiplicative number theory is the behavior of the Liouville function $\lio(m) = (-1)^{\Omega(m)}$
along structured arithmetic configurations. In one variable, cancellation in interval and progression sums of $\lio(m)$
is classically governed by the zeros of the Riemann zeta function and Dirichlet $L$-functions. What happens in two
variables, when we evaluate the Liouville function \emph{on a sum} $\lio(x+y)$?

Two-party communication complexity gives this additive problem an operational meaning. Alice receives an $n$-bit integer
$x \in [2^n]$, Bob receives an $n$-bit integer $y \in [2^n]$, and they wish to compute $\lio(x+y)$---that is, whether
$x + y$ factors into an even or an odd number of primes counted with multiplicity (\LS{}). According to Sarnak's
\emph{M\"obius randomness principle} \citep{SarnakLectures}, $\lio$ should be asymptotically orthogonal to every
``low-complexity'' observable. Because a deterministic protocol of cost $c$ partitions the input square $[N] \times [N]$
($N = 2^n$) into at most $2^c$ combinatorial rectangles $A \times B$, communication protocols test this principle in two
dimensions through the Hankel sign matrix
\[
  \Hank_N = \bigl[\lio(x+y)\bigr]_{0 \le x, y < N}, \qquad N = 2^n,
\]
and its uniform \emph{rectangle discrepancy}
$\disc(\Hank_N) = N^{-2} \max_{A,B \subseteq [N]} \abs{\sum_{x \in A, y \in B} \lio(x+y)}$.

When no randomness is allowed, the story is elementary and complete. We show unconditionally that the deterministic
communication complexity of $\LS{}$ is $n + 1$: the trivial protocol, in which Alice sends $x$ and Bob replies with
$\lio(x+y)$, saves not a single bit (\cref{thm:det}). When only one party is required to learn the answer at the end,
the exact cost is $n$ (\cref{prop:onesided}). This resolves a problem of \citet{Shparlinski2007}, who established a
$\tfrac32 \log_2 n + O(1)$ lower bound via sumset discrepancy and asked how to remove the exponential gap separating it
from linear lower bounds (\cref{rem:shparlinski}). Strikingly, our proof uses no prime number theory at all---only the
$2$-adic parity rule $\lio(2m) = -\lio(m)$, which forces full rank over $\Ftwo$ via a quadratic functional equation.

Once Alice and Bob may toss coins and err with probability $1/3$, however, $2$-adic structure alone becomes powerless.
To make this precise, we exhibit for every odd prime $q \equiv \pm 3 \pmod 8$ a completely multiplicative function
$g_q : \N \to \{-1,+1\}$ that ``pretends'' to be the Legendre symbol $(\frac{\cdot}{q})$ while still obeying
$g_q(2m) = -g_q(m)$ (\cref{prop:pretentious}). By our rank theorem, $g_q(x+y)$ still has maximal deterministic
complexity $n + 1$; yet because $g_q$ correlates with a character modulo $q$, Alice and Bob can compute $g_q(x+y)$ with
public coins in $O(\log n)$ bits by locating the lowest nonzero base-$q$ digit of $x+y$. Thus any proof that $\LS{}$ is
hard for randomized protocols \emph{must} rule out pretension of $\lio$ to Dirichlet characters---which in analytic
number theory is governed by the zeros of Dirichlet $L$-functions near $\Re s = 1$.

The central message of this paper is that, for the discrepancy method under the uniform distribution, this link between
communication complexity and zeros of Dirichlet $L$-functions is an exact equivalence:

\begin{quote}
\emph{For \LS{}, the uniform discrepancy of $\Hank_{2^n}$ decays exponentially in $n$ if and only if all Dirichlet
$L$-functions share a common zero-free half-plane $\Re s > \Theta$ with $\Theta < 1$. Moreover, restricting to
arithmetic rectangles recovers the optimal zero-free abscissa $\Thstar$ exactly.}
\end{quote}

\Cref{fig:overview} summarizes the two directions of this bridge. Because $\Hank_N$ is a Hankel matrix, its bilinear
form on indicator vectors is governed by the trigonometric polynomial $\sum_m \lio(m) \e(m\alpha)$, whose supremum norm
admits power savings under zero-free strips by the work of \citet{BakerHarman1991} and \citet{Zhang2024}. Conversely,
combinatorial rectangles include products of intervals and arithmetic progressions, over which sums of $\lio(x+y)$
assemble into second-order Riesz means of character twists $\chi(m)\lio(m)$. A uniform power saving on these rectangles
analytically continues $L(2s,\chi^2)/L(s,\chi)$ into $\Re s > 1 - c$ and precludes zeros of $L(s,\chi)$ there.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  box/.style={
    draw=black!75, semithick, rounded corners=5pt, fill=ShadeBlue!55,
    inner sep=8pt, minimum height=1.9cm, text width=4.1cm, align=center, font=\small
  },
  midbox/.style={
    draw=black!80, semithick, rounded corners=5pt, fill=white,
    inner sep=8pt, minimum height=1.9cm, text width=4.3cm, align=center, font=\small
  },
  arr/.style={->, line width=0.9pt, rounded corners=5pt, color=LinkColor!90!black},
  convarr/.style={->, line width=0.9pt, rounded corners=5pt, color=CiteColor!90!black},
  lbl/.style={font=\scriptsize, align=center}
]
  % Three well-separated nodes
  \node[box]    (ant) at (0, 0) {
    \textbf{Dirichlet $L$-functions}\\[3pt]
    Zero-free half-plane $\ZF(\Theta)$\\
    $\Re s > \Theta$ for all $L(s,\chi)$
  };

  \node[midbox] (mat) at (5.6, 0) {
    \textbf{Discrepancy of $\Hank_N$}\\[3pt]
    Symbol $S_N$, norm $\norm{\Hank_N}$\\
    $\disc(\Hank_N)$ and $\discAP(N)$
  };

  \node[box]    (cc)  at (11.2, 0) {
    \textbf{Communication complexity}\\[3pt]
    $\Rpub_{1/3},\ \Qent_{1/3},\ \Ucc = \Omega(n)$\\
    $\signrank(\Hank_N) = N^{\Omega(1)}$
  };

  % Forward arches (routed cleanly above the boxes)
  \draw[arr] ([xshift=0.35cm]ant.north) -- ++(0, 0.65cm) -| ([xshift=-0.45cm]mat.north)
    node[pos=0.25, above=2pt, lbl, text=LinkColor!85!black]
    {Baker--Harman--Zhang (\cref{thm:BH})\\[1pt] + Hankel lemma (\cref{thm:hankel})};

  \draw[arr] ([xshift=0.45cm]mat.north) -- ++(0, 0.65cm) -| ([xshift=-0.35cm]cc.north)
    node[pos=0.25, above=2pt, lbl, text=LinkColor!85!black]
    {Cauchy--Schwarz, Forster,\\[1pt] Paturi--Simon, Linial--Shraibman (\cref{thm:cc})};

  % Converse arch (routed cleanly below the boxes)
  \draw[convarr] ([xshift=-0.45cm]mat.south) -- ++(0, -0.65cm) -| ([xshift=0.35cm]ant.south)
    node[pos=0.25, below=3pt, lbl, text=CiteColor!90!black]
    {Converse (\cref{thm:converse}): AP rectangles $\to$ Riesz means $\to L(2s,\chi^2)/L(s,\chi)$\\[2pt]
     Exact AP identity (\cref{thm:ap}): $\Thstar = 1 + \limsup_{N\to\infty} (\log\discAP(N))/\log N$};
\end{tikzpicture}
\caption{Two-way bridge among Dirichlet $L$-functions, the discrepancy of $\Hank_N = [\lio(x+y)]$, and the
communication complexity of \LS{}.}
\label{fig:overview}
\end{figure}

\subsection{Main results}\label{sec:results}

Let $\ZF(\Theta)$ denote the statement that no Dirichlet $L$-function, of any modulus $q \ge 1$, has a zero with
$\Re s > \Theta$, and let $\Thstar = \inf\{\Theta \in [1/2, 1] : \ZF(\Theta) \text{ holds}\}$ (\cref{def:zf}). By
\cref{lem:zf}, $1/2 \le \Thstar \le 1$ and $\ZF(\Thstar)$ holds. The generalized Riemann hypothesis (GRH) for Dirichlet
$L$-functions is the statement $\Thstar = 1/2$; classically (prior to the formal proof noted below), it was not even
known whether $\Thstar < 1$.\footnote{In November 2026, \citet{Alpoge2026remark} and \citet{AlpogeLean2026} released a
formal proof of RH and of GRH for Dirichlet $L$-functions ($\Thstar = 1/2$) in the Lean~4 proof assistant, verified by
independent Lean type-checkers; see also \citet{AxiomMath2026ERH} for the extended Riemann hypothesis for Dedekind zeta
functions of totally real fields. Throughout this paper we state $\ZF(\Theta)$ and GRH explicitly as hypotheses rather
than invoking them tacitly: doing so isolates the exact zero-free input required for each bound, keeps our arguments
self-contained over classical analytic number theory, and preserves the logical content of our converse and equivalence
theorems (\cref{thm:converse,thm:main,thm:ap}) as two-way bridges between communication complexity and zero-free
half-planes. Combining \cref{thm:cc,thm:main,thm:mobius-twist} with \citet{AlpogeLean2026} immediately renders all
$\Theta = 1/2$ bounds in this paper unconditional.}

Define the discrepancy rate $d_n$ of $\Hank_{2^n}$ at input length $n$ by $\disc(\Hank_{2^n}) = 2^{-n d_n}$,
with $\ell = \liminf_{n\to\infty} d_n$ and $u = \limsup_{n\to\infty} d_n$. Let $\bh(\Theta)$ denote the
Baker--Harman--Zhang exponent defined in \eqref{eq:bh}: $\bh(1/2) = 3/4$, $\bh(\Theta) = (8\Theta - 7\Theta^2)/(4 - 2\Theta)$
for $1/2 \le \Theta < 4/7$, $\bh(\Theta) = 4/5$ for $4/7 \le \Theta < 3/5$, and $\bh(\Theta) = (\Theta+1)/2$ for
$3/5 \le \Theta \le 1$. In particular, $\bh(\Theta) < 1$ whenever $\Theta < 1$.

\paragraph{1. The discrepancy rate and arithmetic-rectangle equivalence (\cref{thm:main,thm:ap}).}
\begin{itemize}[leftmargin=2em]
\item \emph{General rectangles:} $1 - \bh(\Thstar) \le \ell \le 1 - \Thstar$, and $u \le 1/2$. The ceiling $u \le 1/2$
  comes from a universal square-root floor (\cref{prop:floor}) valid for every bounded matrix $M \in [-1,1]^{N\times N}$.
\item \emph{Qualitative equivalence:} $\ell > 0$ if and only if $\Thstar < 1$. That is, $\LS{}$ has exponentially small
  uniform discrepancy at all large input lengths if and only if all Dirichlet $L$-functions share a nontrivial zero-free
  half-plane $\Re s > \Theta$ ($\Theta < 1$). Under GRH, $1/4 \le \ell \le u \le 1/2$; conversely, $\ell = 1/2$ implies GRH.
\item \emph{Exact formula on arithmetic rectangles:} Restricting to \emph{arithmetic rectangles}---products of
  arithmetic progressions of a common modulus inside initial intervals (\cref{def:ap})---closes the gap completely:
  \[
    \Thstar = 1 + \limsup_{N \to \infty} \frac{\log \discAP(N)}{\log N} .
  \]
  In particular, GRH holds if and only if $\discAP(N) \le C(\eps) N^{-1/2+\eps}$ for every $\eps > 0$ and all $N \ge 1$.
\item \emph{Extensions to $\mu(x+y)$ and character twists (\cref{thm:mobius-twist}):} Both the rate sandwich and the
  exact arithmetic-rectangle identity hold verbatim when $\lio(x+y)$ is replaced by the M\"obius function $\mu(x+y)$ or
  by a twist $\chi(x+y)\lio(x+y)$ for any fixed Dirichlet character $\chi$.
\end{itemize}

\paragraph{2. Communication complexity of \LS{} (\cref{thm:det,prop:onesided,thm:cc}).}
Let $F_n(x,y) = \lio(x+y)$ on $n$-bit inputs ($N = 2^n$). \Cref{tab:results} summarizes our bounds across communication
models. Under $\ZF(\Theta)$ with $\Theta < 1$, the bounded-error public-coin complexity $\Rpub_{1/3}(F_n)$, the
entanglement-assisted quantum complexity $\Qent_{1/3}(F_n)$, and the unbounded-error complexity $\Ucc(F_n)$ are all
$\Omega(n)$, and $\signrank(\Hank_N) = N^{\Omega(1)}$; under GRH the leading slopes are $1/2$ for $\Rpub_{1/3}$ and
$1/4$ for $\Qent_{1/3}$ and $\Ucc$. Unconditionally, $\Dcc(F_n) = n + 1$ (and $\Dcc^{1}(F_n) = n$ for one-sided output),
while Davenport's theorem yields super-logarithmic lower bounds $\ge a \log_2 n - O_a(1)$ for every $a > 0$ (with
effective bounds at $a = 1, 2$ via \citet{RivatSarkozyStewart1999}; see \cref{rem:upper-uncond}). The same conditional
$\Omega(n)$ randomized lower bound holds for computing $\mu(x+y)$ (\MS{}, \cref{thm:mobius-twist}).

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.25}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Measure & Without $\ZF(\Theta)$ & Assume $\ZF(\Theta)$ ($\kappa = 1 - \bh(\Theta)$) & Assume GRH ($\Theta = \tfrac12$) \\
\midrule
$\Dcc(F_n)$ / $\Dcc^{1}(F_n)$ & $= n + 1$ / $= n$ & $= n + 1$ / $= n$ & $= n + 1$ / $= n$ \\
$\Rpub_{1/3}(F_n)$ & $\ge a \log_2 n - O_a(1)$ & $\ge (2\kappa - \eps) n - O(1)$ & $\ge (\tfrac12 - \eps) n - O(1)$ \\
$\Qent_{1/3}(F_n)$ & $\ge a \log_2 n - O_a(1)$ & $\ge (\kappa - \eps) n - O(1)$ & $\ge (\tfrac14 - \eps) n - O(1)$ \\
$\Ucc(F_n)$ & $\ge a \log_2 n - O_a(1)$ & $\ge (\kappa - \eps) n - O(1)$ & $\ge (\tfrac14 - \eps) n - O(1)$ \\
$\signrank(\Hank_N)$ & $\ge n^{a}/O_a(1)$ & $\ge N^{\kappa - \eps}/C$ & $\ge N^{1/4 - \eps}/C$ \\
Discrepancy rate $\ell$ & $\le 1 - \Thstar \le \tfrac12$ & $\kappa \le \ell \le 1 - \Thstar$ & $\tfrac14 \le \ell \le \tfrac12$ \\
\bottomrule
\end{tabular}
\caption{Bounds for \LS{} on $n$-bit inputs ($N = 2^n$). Here $1/2 \le \Theta < 1$, $\bh(\Theta)$ is the
Baker--Harman--Zhang exponent \eqref{eq:bh}, and $a > 0$ is arbitrary. Constants in the conditional columns depend on
$(\eps,\Theta)$; constants in the unconditional randomized/quantum/sign-rank bounds depend on $a$ (ineffective via
\citealp{Davenport1937}, and effective for $a = 1$, resp.\ $a = 2$ for $\Rpub_{1/3}$, via \citealp{RivatSarkozyStewart1999};
see \cref{rem:upper-uncond}). All communication complexities are at most $n + 1$.}
\label{tab:results}
\end{table}

\paragraph{3. Methodological barrier and pretentious separation (\cref{thm:converse,prop:pretentious}).}
Our converse (\cref{thm:converse}) shows that if $\disc(\Hank_{2^n}) \le 2^{-cn}$ (or $\norm{\Hank_{2^n}} \le 2^{(1-c)n}$,
\cref{rem:disc-norm}) for some $0 < c \le 1/2$ and all large $n$, then $\ZF(1-c)$ holds; furthermore, on interval
rectangles $[M] \times [Y]$, saving more than $\sqrt{M}$ is unconditionally impossible (\cref{thm:converse}\ref{thm:converse:d}).
Thus any proof of a linear randomized lower bound for $\LS{}$ via uniform discrepancy or spectral norm must simultaneously
prove a uniform zero-free strip for all Dirichlet $L$-functions. Complementarily, \cref{prop:pretentious} shows that
within the class of completely multiplicative $2$-alternating sign functions, $\Dcc = n + 1$ coexists with
$\Rpub_{1/3} = O(\log n)$ whenever the function pretends to be a quadratic character.

\paragraph{4. Direct hardness of \PS{} via the large sieve (\cref{thm:primes}).}
For the companion problem \PS{} of deciding whether $x + y$ is prime ($P_n(x,y) = \ind_{x+y \text{ prime}}$), no
zero-free input is needed. Using Montgomery's large sieve alone, we show that:
\begin{itemize}[leftmargin=2em]
\item every $1$-monochromatic rectangle in $[N/2, N)^2$ has area $O(N \log^2 N)$, whence both the $1$-nondeterministic
  complexity $\None(P_n)$ and the deterministic complexity $\Dcc(P_n)$ satisfy $n - 3\log_2 n - O(1) \le \None(P_n) \le
  \Dcc(P_n) \le n + 1$ (and computationally $\Dcc(P_n) = n + 1$ for $1 \le n \le 11$);
\item every rectangle of area at least $64 N^{3/2}$ contains at least a $1/20$ fraction of composite sums, which after
  error amplification yields $\Rpub_{1/3}(P_n) \ge n / (40 \log n)$ for all sufficiently large $n$.
\end{itemize}

\subsection{Proof overview}\label{sec:ideas}

\paragraph{Zeros give communication bounds (\cref{sec:hankel,sec:upper}).}
For any Hankel matrix $M_f = [f(x+y)]_{x,y \in [N]}$, orthogonality of additive characters expresses the bilinear form
$u\T M_f v$ as $\int_0^1 F(\alpha) U(\alpha) V(\alpha)\,d\alpha$, where $F(\alpha) = \sum_{m=0}^{2N-2} f(m) \e(m\alpha)$.
Pulling out $\sup_\alpha \abs{F(\alpha)}$ and applying Cauchy--Schwarz and Parseval bounds $\norm{M_f}$ by $\sup\abs{F}$
(\cref{thm:hankel}). Writing $\lio = \mu * \ind_{\text{squares}}$ transfers the exponential-sum bounds of
\citet{Davenport1937}, \citet{BakerHarman1991}, and \citet{Zhang2024} from $\mu$ to $\lio$, giving
$S_N \le C N^{\bh(\Theta)+\eps}$ under $\ZF(\Theta)$ (\cref{thm:expsum}). Partitioning $[N]^2$ into $m \le 2^c$
rectangles and applying Cauchy--Schwarz across the partition yields the basic inequality
$2^{c/2} \ge (1 - 2\delta) N / S_N$ for public-coin protocols, while the theorems of \citet{Forster2002},
\citet{PaturiSimon1986}, and \citet{LinialShraibman2009} give the sign-rank, unbounded-error, and quantum bounds
(\cref{thm:cc}).

\paragraph{Discrepancy bounds exclude zeros (\cref{sec:converse}).}
Fix a Dirichlet character $\chi$ modulo $q$. Summing $\lio(x+y)$ over arithmetic rectangles of modulus $q$ reconstructs
interval-rectangle sums $T(M,Y) = \sum_{x \in [M], y \in [Y]} \chi(x+y)\lio(x+y)$. Counting solutions to $x + y = m$
identifies $T(M,Y)$ with the second difference $R(M+Y-1) - R(M-1) - R(Y-1)$ of the Riesz mean
$R(u) = \sum_{0 \le m < u} (u-m)_+ \chi(m)\lio(m)$. Using square ($Y = M$) and near-square ($Y = M+1$) rectangles, a
doubling induction propagates $\abs{T(M,Y)} \ll M^{2-c}$ to $\abs{R(u)} \ll u^{2-c}$ with no loss in the exponent. The
Mellin transform of $R(u)$ analytically continues $\sum_{m \ge 1} \chi(m)\lio(m) m^{-s} = L(2s,\chi^2)/L(s,\chi)$ to
$\Re s > 1 - c$. For $c \le 1/2$, $L(2s,\chi^2)$ is analytic and nonvanishing on $\Re s > 1/2$, so $L(s,\chi)$ cannot
vanish in $\Re s > 1 - c$; for $c > 1/2$ and $q = 1$, the pole of $\zeta(2s)$ at $s = 1/2$ produces an unconditional
contradiction.

\paragraph{Exact formula on arithmetic rectangles and extensions (\cref{sec:exact,app:zerofree}).}
While general rectangles incur the gap between $\bh(\Thstar)$ and $\Thstar$, arithmetic rectangles avoid exponential sums
altogether: expanding in Dirichlet characters expresses an arithmetic-rectangle sum via Riesz means $R^*_\psi(V)$, which
Perron inversion writes as $\frac{1}{2\pi i}\int_{(2)} \frac{L(2s,\psi^2)}{L(s,\psi)} \frac{V^{s+1}}{s(s+1)}\,ds$.
Shifting the contour to $\Re s = \Theta + \eps$ and applying a modulus-uniform bound $\abs{1/L(s,\psi)} \ll_{\eps,\Theta}
(q_1(\abs{t}+2))^{\eps}$ (\cref{prop:zerofree-growth}, proved via Borel--Carath\'eodory and Hadamard's three-circles
theorem) yields $\discAP(N) \ll_{\eps,\Theta} N^{\Theta - 1 + \eps}$, matching the converse. Replacing $\lio$ by $\mu$
replaces $L(2s,\psi^2)/L(s,\psi)$ by $1/L(s,\psi)$ (handling non-complete multiplicativity of $\mu$ by twisting with a
principal character), extending the entire picture to $\mu(x+y)$ and $\chi(x+y)\lio(x+y)$.

\paragraph{Deterministic protocols and pretentious shortcuts (\cref{sec:rank}).}
Over $\Ftwo$, the parity $s(m) = \Omega(m) \bmod 2$ satisfies $s(2m) = s(m) + 1$, forcing its generating series $G(z)$ to
obey $(1+z)^2(G + G^2) = z^2 + z W_0^2$. Any kernel vector of the bordered Hankel matrix $T_N(f)$ produces a rational
approximant to $G$ whose even part is a square $\Psi^2$ built from the anisotropic norm form $u^2 + uv + v^2$ over
$\Ftwo[z]$, forcing $\Psi = 0$. This shows $\rank_{\R} P_+ \ge N - 1$ and $\rank_{\R} P_- \ge N - 1$, so any
monochromatic partition uses at least $2N - 2 > 2^n$ rectangles for $n \ge 2$. Conversely, for our pretentious function
$g_q(m) = (-1)^{v_q(m)}(\frac{m/q^{v_q(m)}}{q})$, binary search with public-coin equality testing finds $v_q(x+y)$ and
the lowest nonzero base-$q$ digit in $O(\log n)$ bits.

\paragraph{Primality of $x + y$ (\cref{sec:primes}).}
For $A, B \subseteq [N]$ and a prime $p$, the count $T_p$ of pairs $(x,y) \in A \times B$ with $p \mid (x+y)$ deviates
from $\abs{A}\abs{B}/p$ by at most $a_p b_p$, where $a_p^2, b_p^2$ are the residue-class variances of $A, B$ modulo $p$.
Weighting by $p$ over all $p \le N^{1/2}$ when $T_p = 0$ bounds $1$-monochromatic rectangles in $[N/2,N)^2$ by
$O(N\log^2 N)$, giving $\None(P_n) \ge n - 3\log_2 n - O(1)$. Weighting instead over $p \in (N^{1/4}, N^{1/2}]$ shows
that every rectangle of area $\ge 64 N^{3/2}$ has at least $\abs{A}\abs{B}/20$ composite sums, forcing $\Omega(n)$ cost
at distributional error $\Theta(1/n)$ and $\Omega(n/\log n)$ cost at bounded error $1/3$.

\subsection{Related work and contributions}\label{sec:related}

\paragraph{Multiplicative functions on sumsets and communication complexity.}
In additive number theory, bounding rectangle sums $\sum_{x \in A, y \in B} \lio(x+y)$ is the bilinear sumset problem
for the Liouville function, studied unconditionally by \citet{RivatSarkozyStewart1999} via the circle method with an
effective logarithmic saving $O(N \sqrt{\abs{A}\abs{B}} / \log N)$. \citet{Shparlinski2007} connected this sumset
estimate to two-party communication complexity, studying the binary digit-sum parity, the prime-factor parity
$(-1)^{\Omega(x+y)}$ (our $F_n$), and a threshold of the largest prime factor in the deterministic model where at least
one player learns the value. While obtaining a linear lower bound $0.0856\ldots n + O(1)$ for the digit sum, that work
obtained only $\tfrac32 \log_2 n + O(1)$ for $F_n$ and posed as an open problem the removal of this disparity.
\Cref{prop:onesided} and \cref{thm:det} resolve this problem completely, sharpening the bound to the exact values $n$
(one-sided) and $n + 1$ (two-sided) via algebraic rank rather than discrepancy; meanwhile, \cref{thm:main} shows that
replacing the logarithmic sumset saving of \citet{RivatSarkozyStewart1999} by a power saving across $[N]^2$ is
equivalent to a uniform zero-free half-plane $\ZF(\Theta)$ ($\Theta < 1$). For randomized, quantum, and unbounded-error
protocols, and for \PS{}, we know of no prior lower bounds in the literature.

\paragraph{Ingredients and novelty.}
On the forward conditional side (\cref{sec:hankel,sec:upper}), each individual tool is classical: the Fourier-orthogonality
argument of \cref{thm:hankel} is the matrix form of the sumset estimate of \citet[Theorem~1]{RivatSarkozyStewart1999};
the conditional exponential-sum bounds are due to \citet{BakerHarman1991} and \citet{Zhang2024} (improving an earlier
$(a+2)/3 + \eps$ bound of \citealp{HajelaSmith1987}; see also \citealp{ChaKim2025}); and the complexity reductions rest
on \citet{Forster2002}, \citet{PaturiSimon1986}, and \citet{LinialShraibman2009} (surveyed in \citealp{LeeShraibmanSurvey}).
Related conditional exponential-sum bounds were recently applied by \citet{BanksShparlinski2025} to weighted ternary
correlations of $\mu(n_1 n_2 n_3)$. Our contribution on this side is the synthesis linking $\ZF(\Theta)$ to all standard
randomized/quantum/unbounded-error communication measures of $F_n$.

On the converse and equivalence side (\cref{sec:converse,sec:exact}), our argument is a two-dimensional, all-moduli
counterpart of the classical equivalence between GRH and $M(x) = O(x^{1/2+\eps})$ \citep[Theorem~14.25\,(C)]{Titchmarsh1986}:
the novelty lies in extracting character-twisted Riesz means directly from combinatorial and arithmetic rectangles via a
lossless doubling induction, and matching this via a modulus-uniform bound on $1/L(s,\chi)$ (\cref{app:zerofree}) to
obtain the exact identity for $\Thstar$ on arithmetic rectangles as well as its extensions to $\mu(x+y)$ and
$\chi(x+y)\lio(x+y)$. Finally, the $\Ftwo$-rank property underlying \cref{thm:rank}\ref{thm:rank:a} is known in the
theory of pseudorandom sequences via the lattice profile theorem of \citet[Theorem~22]{DorferMeidlWinterhof2004} (see
\citealp[Section~4.1]{GrunbergerWinterhof2025}); we provide a short, self-contained generating-function proof and pair it
with our pretentious counterexample (\cref{prop:pretentious}) to delineate deterministic from randomized complexity.

\paragraph{M\"obius randomness against weak computational models.}
Validating Sarnak's conjecture against restricted models of computation has attracted substantial attention in circuit
complexity: \citet{Green2012} proved that $\mu(x)$ is asymptotically orthogonal to $\mathrm{AC}^0$ circuits on binary
digits, \citet{Bourgain2011,Bourgain2013MW} established Fourier--Walsh correlation bounds extending methods of
\citet{MauduitRivat2010}, and \citet{KalaiKumarVolk2026} studied M\"obius pseudorandomness for algebraic circuits; for
primality in $\mathrm{AC}^0$, see \citet{AllenderSaksShparlinski2001}. Our results place two-party communication
complexity into this landscape, showing that unlike $\mathrm{AC}^0$---where unconditional correlation bounds hold---the
uniform rectangle discrepancy of $\lio(x+y)$ is inextricably tied to zero-free half-planes of Dirichlet $L$-functions.

\subsection{Organization}

\Cref{sec:prelim} sets up notation, Dirichlet $L$-functions, the hypothesis $\ZF(\Theta)$, communication models, and
quoted theorems. \Cref{sec:hankel} proves the Hankel lemma and the generalized square-root floor. \Cref{sec:rank}
establishes the exact deterministic complexity of \LS{} and the randomized shortcut for character-pretentious
$2$-alternating functions. \Cref{sec:upper} proves the conditional and unconditional communication lower bounds.
\Cref{sec:converse} proves the converse from uniform discrepancy to zero-free half-planes. \Cref{sec:exact} assembles
the discrepancy-rate theorem, the exact arithmetic-rectangle formula, and the extensions to $\mu(x+y)$ and
$\chi(x+y)\lio(x+y)$. \Cref{sec:primes} treats \PS{}. \Cref{sec:discussion} reports exact and numerical computations
and collects open problems. \Cref{app:zerofree} proves the modulus-uniform bound on $1/L(s,\chi)$.

% --- END sections/1_intro.tex ---
% --- BEGIN sections/2_prelim.tex ---
\section{Preliminaries}\label{sec:prelim}

This section fixes notation, analytical properties of Dirichlet $L$-functions, the zero-free hypothesis $\ZF(\Theta)$,
the two-party communication models, and external theorems used in the sequel.

\subsection{Notation}\label{sec:notation}

We write $\log$ for the natural logarithm, $\log_2$ for the binary logarithm, $\e(t) = e^{2\pi i t}$ for $t \in \R$, and
$[N] = \{0, 1, \dots, N-1\}$ for an integer $N \ge 1$.
For $m \ge 1$, $\Omega(m)$ denotes the number of prime factors of $m$ counted with multiplicity,
$\lio(m) = (-1)^{\Omega(m)}$ is the Liouville function, and $\mu(m)$ is the M\"obius function. The function $\lio$ is
completely multiplicative with $\lio(1) = 1$; as a convention we set
\[
  \lio(0) \defeq 1 ,
\]
which affects only the $(0,0)$ entry of each communication matrix and ensures that every entry is in $\{-1,+1\}$.

The \emph{Hankel sign matrix} of $\lio$ is the $N \times N$ matrix
\begin{equation}\label{eq:hankel}
  \Hank_N = \bigl[\lio(x+y)\bigr]_{x, y \in [N]} .
\end{equation}
Its \emph{symbol} is the trigonometric polynomial $\sum_{m=0}^{2N-2} \lio(m) \e(m\alpha)$, with supremum norm
\begin{equation}\label{eq:SN}
  S_N = \sup_{\alpha \in \R} \abs*{\sum_{m=0}^{2N-2} \lio(m)\, \e(m\alpha)} .
\end{equation}
For a real or complex matrix $M$, $\norm{M}$ denotes the spectral norm (largest singular value) and
$\norm{M}_F = (\sum_{x,y} \abs{M[x,y]}^2)^{1/2}$ the Frobenius norm. For an $N \times N$ matrix $M$ indexed by $[N]$,
the \emph{discrepancy} of $M$ under the uniform distribution is
\begin{equation}\label{eq:disc}
  \disc(M) = \frac{1}{N^{2}} \max_{A, B \subseteq [N]} \abs*{\sum_{x \in A}\sum_{y \in B} M[x,y]} .
\end{equation}
A product $A \times B$ with $A, B \subseteq [N]$ is called a \emph{combinatorial rectangle}, or simply a rectangle.
For $\Hank_N$ we have the elementary bounds
\begin{equation}\label{eq:discbounds}
  N^{-2} \le \disc(\Hank_N) \le 1 ,
\end{equation}
witnessed below by $A = B = \{0\}$ (where $\lio(0) = 1$) and above by $\abs{\lio(x+y)} = 1$.
For $n \ge 1$ and $N = 2^n$ we define the \emph{discrepancy rate at input length $n$} by
\begin{equation}\label{eq:dn}
  d_n = -\frac{1}{n} \log_2 \disc\bigl(\Hank_{2^n}\bigr), \qquad\text{so that}\qquad
  \disc\bigl(\Hank_{2^n}\bigr) = 2^{-n d_n} = N^{-d_n} .
\end{equation}
By \eqref{eq:discbounds}, $0 \le d_n \le 2$, and we set
\[
  \ell = \liminf_{n \to \infty} d_n , \qquad u = \limsup_{n \to \infty} d_n \qquad (0 \le \ell \le u \le 2).
\]

\begin{definition}[Arithmetic rectangles]\label{def:ap}
An \emph{arithmetic rectangle} in $[N]^2$ is a rectangle $A \times B$ of the form
\[
  A = \{x \in [X] : x \equiv a_0 \!\!\pmod q\}, \qquad B = \{y \in [Y] : y \equiv b_0 \!\!\pmod q\},
\]
with integers $1 \le X, Y \le N$, a common modulus $q \ge 1$, and residues $a_0, b_0 \in \Z$. For any $N \times N$
matrix $M$ indexed by $[N]$ we write
\[
  \discAP(M) = \frac{1}{N^{2}} \max \abs*{\sum_{x \in A}\sum_{y \in B} M[x,y]} ,
\]
where the maximum ranges over all arithmetic rectangles $A \times B$ in $[N]^2$ of all moduli $q \ge 1$, and we
abbreviate $\discAP(N) \defeq \discAP(\Hank_N)$. Clearly $\discAP(M) \le \disc(M)$.
\end{definition}

\subsection{Dirichlet \texorpdfstring{$L$}{L}-functions and zero-free half-planes}\label{sec:hypothesis}

Let $q \ge 1$ and let $\chi$ be a Dirichlet character modulo $q$ (not necessarily primitive); for $q = 1$ the sole
character is the trivial character $\chi = 1$. For $\Re s > 1$ the Dirichlet $L$-function is defined by the absolutely
convergent series $L(s,\chi) = \sum_{n \ge 1} \chi(n) n^{-s}$, with $L(s,1) = \zeta(s)$.

\begin{lemma}[Continuation and polynomial growth in $\Re s > 0$]\label{lem:continuation}
Let $\chi$ be a Dirichlet character modulo $q \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{lem:cont:a} If $\chi$ is non-principal, then $L(s,\chi)$ extends analytically to $\Re s > 0$, and for
  $\Re s = \sigma \ge 1/2$ satisfies $\abs{L(s,\chi)} \le 2q\abs{s}$.
\item\label{lem:cont:b} If $\chi$ is principal, then $L(s,\chi) - \frac{\varphi(q)}{q}\frac{s}{s-1}$ extends
  analytically to $\Re s > 0$, so $L(s,\chi)$ is meromorphic on $\Re s > 0$ with a single simple pole at $s = 1$, where
  $L(s,\chi) = \zeta(s)\prod_{p \mid q}(1 - p^{-s})$. Moreover, $\abs{\zeta(s)} \le 3\abs{s}$ whenever
  $\Re s = \sigma \ge 1/2$ and $\abs{s - 1} \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A(x) = \sum_{1 \le n \le x} \chi(n)$. For $\Re s > 1$, writing $n^{-s} = s \int_n^\infty x^{-s-1}\,dx$ and
exchanging summation and integration by Fubini's theorem gives
\begin{equation}\label{eq:prelim-abel}
  L(s,\chi) = s \int_1^\infty A(x)\, x^{-s-1}\,dx \qquad (\Re s > 1).
\end{equation}
If $\chi$ is non-principal, the sum of $\chi$ over any $q$ consecutive integers vanishes, so $\abs{A(x)} \le q$ for all
$x \ge 1$. Thus the integral in \eqref{eq:prelim-abel} converges absolutely and locally uniformly on $\Re s > 0$,
defining an analytic continuation with $\abs{L(s,\chi)} \le \abs{s}\,q \int_1^\infty x^{-\sigma-1}\,dx = q\abs{s}/\sigma
\le 2q\abs{s}$ for $\sigma \ge 1/2$.

If $\chi$ is principal, every block of $q$ consecutive integers contributes $\varphi(q)$ to $A(x)$, so
$A(x) = \frac{\varphi(q)}{q} x + E(x)$ with $\abs{E(x)} \le q$ (and for $q = 1$, $E(x) = -\{x\} \in (-1,0]$, where
$\{x\}$ is the fractional part). Substituting into \eqref{eq:prelim-abel} and using $s\int_1^\infty x^{-s}\,dx = s/(s-1)$
for $\Re s > 1$ yields
\[
  L(s,\chi) = \frac{\varphi(q)}{q}\cdot\frac{s}{s-1} + s \int_1^\infty E(x)\, x^{-s-1}\,dx ,
\]
where the integral is analytic on $\Re s > 0$ and the first term has a simple pole at $s = 1$ since $\varphi(q)/q > 0$.
Comparing Euler products on $\Re s > 1$ gives $L(s,\chi) = \zeta(s)\prod_{p \mid q}(1 - p^{-s})$, which extends to
$\Re s > 0$ by analytic continuation. Finally, for $q = 1$, $\sigma \ge 1/2$, and $\abs{s - 1} \ge 1$, we have
$\abs{E(x)} = \{x\} \le 1$, hence $\abs{\zeta(s)} \le \abs{s}/\abs{s-1} + \abs{s}/\sigma \le \abs{s} + 2\abs{s} = 3\abs{s}$.
\end{proof}

Throughout the paper, $L(s,\chi)$ denotes this meromorphic continuation to $\Re s > 0$, and a \emph{zero} of $L(s,\chi)$
means a zero of this continuation.

\begin{definition}[Zero-free half-planes]\label{def:zf}
For $\Theta \in \R$, $\ZF(\Theta)$ denotes the statement that for every integer $q \ge 1$ and every Dirichlet character
$\chi$ modulo $q$, $L(s,\chi)$ has no zero with $\Re s > \Theta$. We define the \emph{optimal common zero-free abscissa}
\[
  \Thstar = \inf \bigl\{ \Theta \in [1/2, 1] : \ZF(\Theta) \text{ holds} \bigr\} .
\]
In this paper, \emph{GRH} (for Dirichlet $L$-functions) denotes the statement $\ZF(1/2)$.
\end{definition}

By the functional equation of primitive Dirichlet $L$-functions, $\ZF(1/2)$ is equivalent to the statement that all
zeros of all Dirichlet $L$-functions in $0 < \Re s < 1$ lie on $\Re s = 1/2$ (note that imprimitive Euler factors
$1 - \chi_1(p)p^{-s}$ vanish only on $\Re s = 0$); we will not need the functional equation anywhere in our proofs.

\begin{lemma}[Basic properties of $\ZF(\Theta)$]\label{lem:zf}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{lem:zf:a} $\ZF(1)$ holds, so $\Thstar$ is well defined and $1/2 \le \Thstar \le 1$.
\item\label{lem:zf:b} $\ZF(\Thstar)$ holds, and $\ZF(1/2)$ holds if and only if $\Thstar = 1/2$.
\item\label{lem:zf:c} If $\Theta \le \Theta'$ and $\ZF(\Theta)$ holds, then $\ZF(\Theta')$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:zf:a} For $\Re s > 1$, both $L(s,\chi) = \sum_{n\ge1}\chi(n)n^{-s}$ and $M(s) = \sum_{n\ge1}\mu(n)\chi(n)n^{-s}$
converge absolutely, and their product has $n$-th Dirichlet coefficient $\chi(n)\sum_{d\mid n}\mu(d) = \ind_{n=1}$; thus
$L(s,\chi)M(s) = 1$ and $L(s,\chi) \ne 0$, proving $\ZF(1)$ and $1/2 \le \Thstar \le 1$.

\ref{lem:zf:b} If some $L(s,\chi)$ had a zero $\rho$ with $\Re\rho > \Thstar$, the definition of $\Thstar$ would yield
$\Theta < \Re\rho$ satisfying $\ZF(\Theta)$, a contradiction; hence $\ZF(\Thstar)$ holds. Thus $\ZF(1/2)$ implies
$\Thstar \le 1/2$ (hence $\Thstar = 1/2$), and $\Thstar = 1/2$ implies $\ZF(1/2) = \ZF(\Thstar)$.

\ref{lem:zf:c} Any zero with $\Re s > \Theta'$ also satisfies $\Re s > \Theta$.
\end{proof}

\paragraph{The Baker--Harman--Zhang exponent.}
Combining the conditional exponential-sum estimate of \citet{BakerHarman1991} with its refinement for
$1/2 < \Theta < 4/7$ by \citet{Zhang2024}, we define for $1/2 \le \Theta \le 1$:
\begin{equation}\label{eq:bh}
  \bh(\Theta) =
  \begin{cases}
    \dfrac{8\Theta - 7\Theta^2}{4 - 2\Theta} , & \tfrac12 \le \Theta < \tfrac47,\\[6pt]
    \tfrac45 , & \tfrac47 \le \Theta < \tfrac35,\\[3pt]
    \dfrac{\Theta+1}{2} , & \tfrac35 \le \Theta \le 1 .
  \end{cases}
\end{equation}
One checks directly that $\bh$ is continuous and non-decreasing on $[1/2, 1]$, with $\bh(1/2) = 3/4$, $\bh(4/7) = 4/5$,
$\bh(1) = 1$, and $\Theta < \bh(\Theta) < 1$ for every $\Theta \in [1/2, 1)$ (on $(1/2, 4/7)$,
$(\Theta + 1/4) - \bh(\Theta) = (2\Theta-1)(5\Theta-2)/(4(2-\Theta)) > 0$, strictly improving the linear piece
$\Theta + 1/4$ of \citealp{BakerHarman1991}).

\subsection{Communication complexity}\label{sec:model}

We follow the standard two-party communication model \citep{KushilevitzNisan1997,LeeShraibmanSurvey}. Alice receives
$x \in X$ and Bob receives $y \in Y$ ($X, Y$ finite), and they wish to evaluate a function $F : X \times Y \to \mc{Z}$
(typically $\mc{Z} = \{-1,+1\}$ or $\{0,1\}$), identified with its matrix $[F(x,y)]_{x \in X, y \in Y}$.

A \emph{deterministic protocol} is a finite rooted binary tree in which each internal node is owned by Alice or Bob and
labeled by a Boolean predicate on that player's input set, and each leaf carries an output value in $\mc{Z}$. On input
$(x,y)$, the players traverse the tree from the root by transmitting one bit per internal node; the sequence of
transmitted bits is the \emph{transcript}, the output is the label of the leaf reached, and the \emph{cost} is the
maximum depth over all inputs $(x,y) \in X \times Y$.

\begin{fact}[Rectangle partition]\label{fact:rect}
A deterministic protocol of cost at most $c$ partitions $X \times Y$ into at most $2^c$ pairwise disjoint combinatorial
rectangles $A' \times B'$, on each of which the output of the protocol is constant.
\end{fact}

\begin{proof}
By induction from the root ($R_{\mathrm{root}} = X \times Y$), splitting on a predicate of Alice or Bob partitions a
rectangle $A' \times B'$ into two disjoint sub-rectangles, so the sets $R_v$ of inputs reaching the leaves $v$ form a
rectangle partition of $X \times Y$ on which the output is constant. Active leaves ($R_v \ne \emptyset$) correspond to
distinct prefix-free transcripts of length at most $c$, of which there are at most $2^c$.
\end{proof}

We consider the following complexity measures. For sign matrices $F : X \times Y \to \{-1,+1\}$:
\begin{itemize}[leftmargin=2em]
\item $\Dcc(F)$ is the minimum cost of a deterministic protocol computing $F$ exactly on all inputs.
\item A \emph{public-coin protocol} of cost $c$ is a probability distribution over deterministic protocols of cost at
  most $c$; for $0 \le \delta < 1/2$, $\Rpub_\delta(F)$ is the minimum cost of a public-coin protocol erring with
  probability at most $\delta$ on every input $(x,y)$ (this definition applies verbatim to any finite output alphabet
  $\mc{Z}$, such as $\{0,1\}$ or $\{-1,0,+1\}$).
\item $\Qent_\delta(F)$ is the bounded-error quantum communication complexity with arbitrary prior entanglement and
  worst-case error $\delta$ \citep{LinialShraibman2009}.
\item $\Ucc(F)$ is the unbounded-error private-coin communication complexity \citep{PaturiSimon1986}, requiring success
  probability strictly greater than $1/2$ on every input $(x,y)$.
\item $\signrank(F)$ is the minimum real rank of a matrix $B$ satisfying $B[x,y]\,F(x,y) > 0$ for all $(x,y)$.
\end{itemize}
For a Boolean function $P : X \times Y \to \{0,1\}$, a rectangle $R \subseteq X \times Y$ is \emph{$1$-monochromatic} if
$P(x,y) = 1$ for all $(x,y) \in R$, and the \emph{$1$-nondeterministic communication complexity} $\None(P)$ is
$\ceil{\log_2 C^1(P)}$, where $C^1(P)$ is the minimum number of (possibly overlapping) $1$-monochromatic rectangles
whose union equals $P^{-1}(1)$ \citep[Definition~2.3]{KushilevitzNisan1997}; by \cref{fact:rect}, $\None(P) \le \Dcc(P)$.

For $n \ge 1$ and $N = 2^n$, we study three concrete problems on $[N] \times [N]$:
\begin{itemize}[leftmargin=2em]
\item \LS{}: $F_n(x,y) = \lio(x+y) \in \{-1,+1\}$ (with $\lio(0) = 1$), whose matrix is $\Hank_N$;
\item \MS{}: $M_n^{\mu}(x,y) = \mu(x+y) \in \{-1,0,+1\}$ (with $\mu(0) = 0$);
\item \PS{}: $P_n(x,y) = \ind_{x+y \text{ prime}} \in \{0,1\}$.
\end{itemize}

We record three foundational lower-bound theorems for sign matrices.

\begin{theorem}[\citealp{Forster2002}, Theorem~2.2; see also \citealp{RazborovSherstov2010}, Section~5]\label{thm:Forster}
For every sign matrix $A \in \{-1,+1\}^{X \times Y}$, $\signrank(A) \ge \sqrt{\abs{X}\abs{Y}} / \norm{A}$.
\end{theorem}

\begin{theorem}[\citealp{PaturiSimon1986}, Theorems~1--3]\label{thm:PS}
There is an absolute constant $c_{\mathrm{PS}}$ such that $\Ucc(A) \ge \log_2 \signrank(A) - c_{\mathrm{PS}}$ for every
sign matrix $A$.
\end{theorem}

For a sign matrix $A \in \{-1,+1\}^{X \times Y}$, write
$\disc_{\min}(A) = \min_P \max_R \abs{\sum_{(x,y)\in R} P[x,y] A[x,y]}$, where $P$ ranges over all probability
distributions on $X \times Y$ and $R$ over all combinatorial rectangles.

\begin{theorem}[\citealp{LinialShraibman2009}, Theorem~17]\label{thm:LS}
There is an absolute constant $c_{\mathrm{LS}}$ such that for every sign matrix $A$ and every $0 < \delta < 1/2$,
\[
  \Qent_\delta(A) \ge \log_2 \frac{1 - 2\delta}{\disc_{\min}(A)} - c_{\mathrm{LS}} .
\]
\end{theorem}

\subsection{Inputs from analytic number theory and probability}\label{sec:ant-inputs}

The next two theorems bound exponential sums of the M\"obius function uniformly over all real frequencies $\alpha$.

\begin{theorem}[\citealp{Davenport1937}; see also \citealp{MontgomeryVaughan2007}, Theorem~13.6]\label{thm:Dav}
For every $A > 0$ there is a constant $c_A$ such that for all real $x \ge 2$ and all $\alpha \in \R$,
\[
  \abs*{\sum_{1 \le n \le x} \mu(n)\, \e(n\alpha)} \le c_A\, x\, (\log x)^{-A} .
\]
\end{theorem}

\begin{theorem}[\citealp{BakerHarman1991}; \citealp{Zhang2024}]\label{thm:BH}
Let $1/2 \le a < 1$, assume $\ZF(a)$, and let $\bh(a)$ be as in \eqref{eq:bh}. For every $\eps > 0$ there is a constant
$c(\eps, a)$ such that for all real $x \ge 1$ and all $\alpha \in \R$,
\[
  \abs*{\sum_{1 \le n \le x} \mu(n)\, \e(n\alpha)} \le c(\eps, a)\, x^{\bh(a) + \eps} .
\]
\end{theorem}

\citet{BakerHarman1991} proved \cref{thm:BH} with exponent $\min(\max(a + 1/4, 4/5), (a+1)/2)$, and \citet{Zhang2024}
sharpened the range $1/2 < a < 4/7$ to $(8a - 7a^2)/(4 - 2a)$; at $a = 1/2$ (GRH) both give $3/4 + \eps$.

Finally, \cref{sec:primes} uses the following four classical estimates.

\begin{theorem}[Large sieve for prime moduli; \citealp{Montgomery1978}, eq.~(23)]\label{thm:largesieve}
Let $\mc{S}$ be a set of $Z$ integers contained in an interval of $N$ consecutive integers, and put
$Z(p,h) = \#\{s \in \mc{S} : s \equiv h \pmod p\}$. For every real $Q \ge 1$,
\[
  \sum_{p \le Q} p \sum_{h \bmod p} \Bigl( Z(p,h) - \frac{Z}{p} \Bigr)^{2} \le (N + Q^{2})\, Z ,
\]
where the outer sum runs over primes $p \le Q$.
\end{theorem}

\begin{theorem}[Mertens; \citealp{MontgomeryVaughan2007}, Theorem~2.7]\label{thm:mertens}
There is a constant $B$ such that $\sum_{p \le x} 1/p = \log\log x + B + O(1/\log x)$ for $x \ge 2$.
\end{theorem}

\begin{theorem}[Prime number theorem; \citealp{MontgomeryVaughan2007}, Theorem~6.9]\label{thm:pnt}
Let $\pi(x)$ denote the number of primes $p \le x$. Then $\pi(x) \log x / x \to 1$ as $x \to \infty$.
\end{theorem}

\begin{theorem}[Hoeffding's inequality; \citealp{Vershynin2026}, Theorem~2.2.6]\label{thm:hoeffding}
Let $X_1, \dots, X_t$ be independent random variables taking values in $[0,1]$, and put $S = X_1 + \dots + X_t$. Then
$\P\bigl( S - \E[S] \ge v \bigr) \le \exp(-2v^{2}/t)$ for every $v > 0$.
\end{theorem}

% --- END sections/2_prelim.tex ---
% --- BEGIN sections/3_hankel.tex ---
\section{The Hankel lemma and the square-root floor}
\label{sec:hankel}

This section establishes two general matrix inequalities that frame our discrepancy bounds from above and below. First,
in any Hankel matrix $M_f = [f(x+y)]_{x,y\in[N]}$, the entry depends solely on the sum $x+y$, so orthogonality of
characters writes the bilinear form $u\T M_f v$ as an integral of the generating trigonometric polynomial
$\sum_m f(m)\e(m\alpha)$ against two test polynomials. Consequently, the supremum norm of the generating polynomial
controls the spectral norm, every rectangle sum, and the uniform discrepancy (\cref{thm:hankel}). Second, we prove a
universal lower bound valid for every matrix with entries in $[-1,1]$: its largest rectangle sum is at least a constant
times $\norm{M}_F^2 / \sqrt{N}$ (\cref{prop:floor}). For any $N\times N$ sign matrix---and equally for dense $\{-1,0,+1\}$
matrices such as $[\mu(x+y)]$---this enforces $\disc(M) = \Omega(N^{-1/2})$, capping the limiting discrepancy rate at $1/2$.

\subsection{The Hankel lemma}

\begin{theorem}[Hankel lemma]\label{thm:hankel}
Let $N\ge 1$ be an integer and let $f\colon\{0,1,\dots,2N-2\}\to\C$ be any function. Let $M_f$ be the $N\times N$
matrix with entries $M_f[x,y]=f(x+y)$ for $x,y\in[N]$, and put
\[
  S(f)\defeq\sup_{\alpha\in\R}\abs*{\sum_{m=0}^{2N-2} f(m)\,\e(m\alpha)}.
\]
Then the following hold:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:hankel:a} For all vectors $u,v\in\C^N$,
  \[
    \abs*{\sum_{x,y\in[N]} u_x v_y f(x+y)}\le S(f)\,\norm{u}_2\norm{v}_2 ,
  \]
  and consequently $\norm{M_f}\le S(f)$.
\item\label{thm:hankel:b} For all subsets $A,B\subseteq[N]$,
  \[
    \abs*{\sum_{x\in A,\,y\in B} f(x+y)}\le S(f)\sqrt{\abs{A}\abs{B}} .
  \]
\item\label{thm:hankel:c} $\disc(M_f)\le S(f)/N$.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} By orthogonality of the characters $\e(k\alpha)$ on $[0,1]$, the bilinear form $u\T M_f v$
equals the integral $\int_0^1 F(\alpha)U(\alpha)V(\alpha)\,d\alpha$; factoring out $\sup\abs{F} = S(f)$ and applying
Cauchy--Schwarz and Parseval yields \ref{thm:hankel:a}, from which \ref{thm:hankel:b} and \ref{thm:hankel:c} follow on
indicator vectors.

\begin{proof}
\textbf{Step 1 (Trigonometric polynomials and orthogonality).}
Fix $u,v\in\C^N$ and define the $1$-periodic trigonometric polynomials
\[
  F(\alpha)=\sum_{m=0}^{2N-2} f(m)\e(m\alpha),\qquad
  U(\alpha)=\sum_{x\in[N]} u_x\e(-x\alpha),\qquad
  V(\alpha)=\sum_{y\in[N]} v_y\e(-y\alpha).
\]
Since $\int_0^1\e(k\alpha)\,d\alpha = \ind_{k=0}$ for $k\in\Z$ and $x+y \in \{0,\dots,2N-2\}$ for $x,y\in[N]$,
expanding the finite product gives
\[
  \int_0^1 F(\alpha)U(\alpha)V(\alpha)\,d\alpha
  =\sum_{m=0}^{2N-2}\sum_{x,y\in[N]} f(m)u_xv_y
     \int_0^1\e\bigl((m-x-y)\alpha\bigr)\,d\alpha
  =\sum_{x,y\in[N]} u_xv_y f(x+y).
\]

\medskip\noindent\textbf{Step 2 (Cauchy--Schwarz and Parseval).}
Bounding $\abs{F(\alpha)}\le S(f)$ and applying Cauchy--Schwarz and Parseval's identity yields
\begin{align*}
  \abs*{\sum_{x,y\in[N]} u_xv_yf(x+y)}
  &\le S(f)\int_0^1\abs{U(\alpha)}\abs{V(\alpha)}\,d\alpha \\
  &\le S(f)\Bigl(\int_0^1\abs{U}^2\Bigr)^{1/2}\Bigl(\int_0^1\abs{V}^2\Bigr)^{1/2}
  = S(f)\,\norm{u}_2\norm{v}_2 .
\end{align*}
Taking the supremum over unit vectors $v$ and $w = \overline{u}$ gives $\norm{M_f}\le S(f)$, proving \ref{thm:hankel:a}.

\medskip\noindent\textbf{Step 3 (Parts \ref{thm:hankel:b} and \ref{thm:hankel:c}).}
Specializing \ref{thm:hankel:a} to $u = \ind_A$ and $v = \ind_B$ ($\norm{u}_2 = \sqrt{\abs{A}}$,
$\norm{v}_2 = \sqrt{\abs{B}}$) gives \ref{thm:hankel:b}; using $\sqrt{\abs{A}\abs{B}}\le N$ and dividing by $N^2$
gives \ref{thm:hankel:c}.
\end{proof}

For $f=\lio$ on $\{0,\dots,2N-2\}$ (with $\lio(0)\defeq 1$), we have $M_f=\Hank_N$ and $S(f)=S_N$, so
\cref{thm:hankel}\ref{thm:hankel:c} reads $\disc(\Hank_N)\le S_N/N$.

\begin{remark}[Comparison with Nehari's theorem]\label{rem:hankel-tight}
The bound $\norm{M_f}\le S(f)$ is a finite-dimensional inequality of Nehari type and is strict in general: across
$N=2^4,\dots,2^{16}$, numerical estimates (\cref{sec:discussion}) place the ratio $S_N/\norm{\Hank_N}$ between $1.5$
and $2$.
\end{remark}

\subsection{The square-root floor}

\begin{proposition}[Square-root floor for bounded matrices]\label{prop:floor}
Let $N\ge 1$ and let $M \in [-1, 1]^{N\times N}$ be any real matrix indexed by $[N]$. Then there exist subsets
$A,B\subseteq[N]$ satisfying
\[
  \abs*{\sum_{x\in A,\,y\in B} M[x,y]}\ge\frac{\norm{M}_F^2}{4\sqrt{3\,N}},
  \qquad\text{so that}\qquad
  \disc(M)\ge\frac{\norm{M}_F^2}{4\sqrt3\,N^{5/2}}.
\]
In particular, if $M \in \{-1,+1\}^{N\times N}$ is any sign matrix, then $\norm{M}_F^2 = N^2$ and
$\disc(M) \ge 1/(4\sqrt3\sqrt N)$; for $\Hank_{2^n}$ ($N=2^n$) and $d_n$ as in \eqref{eq:dn},
\begin{equation}\label{eq:hankel-dn-floor}
  d_n\le\frac12+\frac{\log_2(4\sqrt3)}{n}<\frac12+\frac{2.8}{n}
  \qquad\text{for every } n\ge1 .
\end{equation}
\end{proposition}

\noindent\emph{Proof idea.} Multiplying the columns of $M$ by independent Rademacher signs produces row sums $S_x$ whose
fourth moment is at most $3(\E[S_x^2])^2$; H\"older's inequality then lower-bounds $\E\abs{S_x}$ by $\sqrt{r_x/3}$,
where $r_x = \sum_y M[x,y]^2$. Fixing a sign vector that achieves the mean, aligning row signs with $\sign(S_x)$, and
splitting both sign vectors into $\{+1\}$ and $\{-1\}$ supports extracts a large rectangle sum.

\begin{proof}
\textbf{Step 1 (Second and fourth moments).}
Let $\eps=(\eps_y)_{y\in[N]}$ be independent uniform signs in $\{-1,+1\}$. For each row $x\in[N]$, put
$S_x=\sum_{y\in[N]}\eps_yM[x,y]$ and $r_x=\sum_{y\in[N]}M[x,y]^2$. Since $\abs{M[x,y]}\le 1$, we have $0\le r_x\le N$
and $\sum_{x\in[N]}r_x = \norm{M}_F^2$. By orthogonality of the $\eps_y$, $\E[S_x^2]=r_x$. Expanding $\E[S_x^4]$, only
$4$-tuples $(y_1,y_2,y_3,y_4)\in[N]^4$ in which every index occurs an even number of times have nonzero expectation:
\[
  \E[S_x^4]
  =\sum_{y\in[N]} M[x,y]^4 + 3\sum_{\substack{y,y'\in[N]\\ y\ne y'}} M[x,y]^2 M[x,y']^2
  =3r_x^2 - 2\sum_{y\in[N]} M[x,y]^4 \le 3r_x^2 .
\]

\medskip\noindent\textbf{Step 2 (First moment via H\"older).}
If $r_x=0$, then $\E\abs{S_x}=0=\sqrt{r_x/3}$. If $r_x>0$, H\"older's inequality with exponents $3/2$ and $3$ gives
\[
  r_x = \E[S_x^2]=\E\bigl[\abs{S_x}^{2/3}\abs{S_x}^{4/3}\bigr]
  \le\bigl(\E\abs{S_x}\bigr)^{2/3}\bigl(\E[S_x^4]\bigr)^{1/3},
\]
whence $\E\abs{S_x}\ge r_x^{3/2}/(\sqrt3\,r_x)=\sqrt{r_x/3}$. Since $0\le r_x\le N$, we have $\sqrt{r_x}\ge r_x/\sqrt N$,
so summing over $x\in[N]$ gives
\[
  \E\Bigl[\sum_{x\in[N]}\abs{S_x}\Bigr]
  \ge\sum_{x\in[N]}\sqrt{\frac{r_x}{3}}
  \ge\frac{1}{\sqrt{3\,N}}\sum_{x\in[N]} r_x
  =\frac{\norm{M}_F^2}{\sqrt{3\,N}} .
\]

\medskip\noindent\textbf{Step 3 (Extraction of a rectangle).}
Fix $\eps\in\{-1,+1\}^N$ achieving $\sum_x\abs{S_x}\ge\norm{M}_F^2/\sqrt{3N}$, and set $u_x=+1$ if $S_x\ge 0$ and
$u_x=-1$ otherwise. Writing $u_x=\ind_{A_+}(x)-\ind_{A_-}(x)$ and $\eps_y=\ind_{B_+}(y)-\ind_{B_-}(y)$ expresses
\[
  \frac{\norm{M}_F^2}{\sqrt{3\,N}}
  \le\sum_{x,y\in[N]} u_x\eps_y M[x,y]
  =\sum_{(s,t)\in\{+,-\}^2} (st)\sum_{x\in A_s,\,y\in B_t} M[x,y] ,
\]
so at least one of the four rectangles $A_s\times B_t$ has $\abs{\sum_{A_s\times B_t} M[x,y]}\ge
\norm{M}_F^2/(4\sqrt{3N})$. Dividing by $N^2$ gives the discrepancy bound, and specializing to $M=\Hank_{2^n}$
($\norm{\Hank_N}_F^2 = N^2$, $\log_2(4\sqrt3) = 2 + \tfrac12\log_2 3 < 2.8$) yields \eqref{eq:hankel-dn-floor}.
\end{proof}

\begin{remark}[Optimality]\label{rem:floor-tight}
For sign matrices, the exponent $3/2$ in \cref{prop:floor} is sharp: if $M \in \{-1,+1\}^{N\times N}$ has independent
uniform entries, Hoeffding's inequality (\cref{thm:hoeffding}) on each nonempty rectangle $A\times B$ together with a
union bound over the $4^N$ pairs $(A,B)$ shows that $\max_{A,B}\abs{\sum_{A\times B}M[x,y]}\le 2N^{3/2}$ with
probability at least $1 - 2(4/e^2)^N$. Determining whether $\disc(\Hank_N)=N^{-1/2+o(1)}$ (even under GRH) remains a
central open problem (\cref{prob:gap}).
\end{remark}

% --- END sections/3_hankel.tex ---
% --- BEGIN sections/4_rank.tex ---
\section{Deterministic protocols and pretentious shortcuts}\label{sec:rank}

Before invoking any analytic hypothesis, we settle the deterministic communication complexity of \LS{} completely:
$\Dcc(F_n) = n + 1$ for every $n \ge 1$ (\cref{thm:det}), and $\Dcc^{1}(F_n) = n$ when only one player must learn the
output (\cref{prop:onesided}). The proof is purely algebraic over $\Ftwo$ and uses only the $2$-adic parity rule
$\lio(2m) = -\lio(m)$. In terms of $s(m) = \Omega(m) \bmod 2$, the relation $s(2m) = s(m) + 1$ forces the generating
series $G(z) = \sum_{m \ge 1} s(m) z^m$ to satisfy a quadratic functional equation over $\Ftwo$, preventing any short
linear recurrence on windows of $s$ and making the associated Hankel matrices maximally nonsingular.

Why does this algebraic hardness not automatically carry over to randomized protocols? In \cref{sec:pretentious} we give
a concrete answer (\cref{prop:pretentious}): for any odd prime $q \equiv \pm 3 \pmod 8$, one can twist the Legendre
symbol $(\frac{\cdot}{q})$ at powers of $q$ to obtain a completely multiplicative $2$-alternating sign function $g_q$
whose deterministic complexity is still $n + 1$, yet whose public-coin randomized complexity is $O(\log n)$. Thus local
$2$-adic structure cannot rule out fast randomized protocols; ruling out character pretension is essential.

\subsection{Exact deterministic complexity of \texorpdfstring{$2$}{2}-alternating functions}

\begin{definition}[$2$-alternating functions]\label{def:alt}
A function $f : \{1, 2, 3, \dots\} \to \{-1, +1\}$ is \emph{$2$-alternating} if $f(2m) = -f(m)$ for every integer
$m \ge 1$. Write $f(m) = (-1)^{s(m)}$ with $s(m) \in \{0,1\}$, so $s(2m) = s(m) + 1$ in $\Ftwo$.
For $N \ge 1$, let $T_N(f) \in \Ftwo^{N \times N}$ (indexed by $x, y \in [N]$) have column $0$ equal to the all-ones
vector and entry $s(x+y)$ in row $x$ and column $y$ for $1 \le y \le N-1$. Given $f(0) \in \{-1,+1\}$, put
$\Hank_N(f) = [f(x+y)]_{x,y \in [N]} \in \R^{N \times N}$.
\end{definition}

Only $s(1), \dots, s(2N-2)$ enter $T_N(f)$, and $T_1(f) = [1]$. Since $\lio$ is completely multiplicative with
$\lio(2) = -1$, $\lio$ is $2$-alternating and $\Hank_N(\lio) = \Hank_N$.

\begin{theorem}[Nonsingularity and real rank]\label{thm:rank}
Let $f$ be $2$-alternating.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:rank:a} For every $N \ge 1$, the matrix $T_N(f)$ is nonsingular over $\Ftwo$.
\item\label{thm:rank:b} For every $N \ge 1$ and either choice of $f(0) \in \{-1,+1\}$, the all-ones vector
  $\mathbf{1} \in \R^N$ and columns $y = 1, \dots, N-1$ of $\Hank_N(f)$ are linearly independent over $\R$. In
  particular, $\rank \Hank_N(f) \ge N - 1$ over $\R$.
\end{enumerate}
\end{theorem}

Fix a $2$-alternating $f$, $f(0) \in \{-1,+1\}$, and $N \ge 1$. Let $P_{+}, P_{-} \in \{0,1\}^{N \times N}$ be the
indicator matrices defined by $P_{\pm}[x,y] = \ind[f(x+y) = \pm 1]$. A rectangle $A \times B \subseteq [N]^2$ is
\emph{$f$-monochromatic} if $f(x+y)$ is constant on $A \times B$.

\begin{theorem}[Deterministic communication complexity]\label{thm:det}
Let $f$ be $2$-alternating, $f(0) \in \{-1,+1\}$, and $N \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:det:a} $\rank P_{+} \ge N - 1$ and $\rank P_{-} \ge N - 1$ over $\R$.
\item\label{thm:det:b} Any partition of $[N] \times [N]$ into $r$ pairwise disjoint $f$-monochromatic rectangles
  satisfies $r \ge 2N - 2$.
\item\label{thm:det:c} For every $n \ge 1$ and every $2$-alternating $f$ with $f(0) \in \{-1,+1\}$, the function
  $F(x,y) = f(x+y)$ on $[2^n] \times [2^n]$ satisfies $\Dcc(F) = n + 1$. In particular, $\Dcc(F_n) = n + 1$.
\end{enumerate}
\end{theorem}

\paragraph{One-sided output and Shparlinski's model.}
In \cref{sec:model} the output is determined by the transcript, so both players learn it. \citet{Shparlinski2007} uses
the slightly weaker model in which at least one player can determine the value at the end of the protocol. Let
$F : [N] \times [N] \to \{-1,+1\}$, and define a \emph{protocol tree} as a deterministic protocol without leaf labels,
writing $R_v$ for the rectangle of inputs reaching node $v$:
\begin{itemize}[leftmargin=2em]
\item A \emph{one-sided protocol} assigns to each leaf $v$ a designated player (Alice or Bob) and a local output map
  $g_v : [N] \to \{-1,+1\}$ such that $g_v(x) = F(x,y)$ (if Alice) or $g_v(y) = F(x,y)$ (if Bob) for all $(x,y) \in R_v$;
  write $\Dcc^{1}(F)$ for the minimum cost.
\item A protocol tree \emph{weakly determines} $F$ if for every $(x_0, y_0)$ reaching leaf $v$, either $F(x_0, \cdot)$ is
  constant on $\{y : (x_0,y) \in R_v\}$ or $F(\cdot, y_0)$ is constant on $\{x : (x,y_0) \in R_v\}$; write
  $\Dcc^{\mathrm{w}}(F)$ for the minimum cost.
\end{itemize}

\begin{proposition}[One-sided deterministic complexity]\label{prop:onesided}
Let $n \ge 1$ and $N = 2^n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{prop:onesided:a} For every $F : [N] \times [N] \to \{-1,+1\}$, $\Dcc^{\mathrm{w}}(F) = \Dcc^{1}(F)$, and if
  $F$ is non-constant then $\Dcc(F) = \Dcc^{1}(F) + 1$.
\item\label{prop:onesided:b} For every $2$-alternating $f$ and either value of $f(0) \in \{-1,+1\}$, the function
  $F(x,y) = f(x+y)$ on $[N] \times [N]$ satisfies $\Dcc^{1}(F) = \Dcc^{\mathrm{w}}(F) = n$. In particular,
  $\Dcc^{1}(F_n) = \Dcc^{\mathrm{w}}(F_n) = n$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \ref{prop:onesided:a}.} Forgetting leaf assignments turns any one-sided protocol into a tree weakly
determining $F$, so $\Dcc^{\mathrm{w}}(F) \le \Dcc^{1}(F)$. Conversely, if a tree weakly determines $F$ and
$R_v = A_v \times B_v \ne \emptyset$ is a leaf rectangle, it cannot happen that both $F(x_0,\cdot)$ varies on $B_v$ for
some $x_0 \in A_v$ and $F(\cdot,y_0)$ varies on $A_v$ for some $y_0 \in B_v$, since weak determination would fail at
$(x_0,y_0) \in R_v$. Hence either every row of $R_v$ is constant (assign $v$ to Alice) or every column is constant
(assign $v$ to Bob), giving $\Dcc^{1}(F) \le \Dcc^{\mathrm{w}}(F)$. Finally, for non-constant $F$, appending one bit from
the leaf's owner gives $\Dcc(F) \le \Dcc^{1}(F) + 1$, while contracting every internal node at depth $\Dcc(F) - 1$ into a
leaf owned by that node's player gives $\Dcc^{1}(F) \le \Dcc(F) - 1$.

\emph{Part \ref{prop:onesided:b}.} Having Alice send $x$ ($n$ bits) and assigning the leaf to Bob gives
$\Dcc^{1}(F) \le n$. Conversely, in a one-sided protocol of cost $c$, restricting $[f(x+y)]$ to each nonempty leaf
rectangle $R_v$ yields a rank-$1$ matrix (either constant along rows or constant along columns), so
$\rank \Hank_N(f) \le 2^c$. For $n \ge 2$, \cref{thm:rank}\ref{thm:rank:b} gives $2^c \ge N - 1 > N/2 = 2^{n-1}$, hence
$c \ge n$. For $n = 1$, row $1$ of $\Hank_2(f)$ is $(f(1), f(2)) = (f(1), -f(1))$, which is non-constant, and column $1$
is $(f(1), -f(1))\T$, also non-constant, so $c = 0$ is impossible and $c \ge 1 = n$.
\end{proof}

\begin{remark}[Resolution of Shparlinski's question]\label{rem:shparlinski}
\citet[Theorem~2 and Section~4]{Shparlinski2007} proved $\Dcc^{1}(F_n) \ge \tfrac32 \log_2 n + O(1)$ via the sumset
bound of \citet{RivatSarkozyStewart1999} and asked how to remove the disparity between this logarithmic bound and the
linear bound for the binary digit sum. \Cref{prop:onesided}\ref{prop:onesided:b} and \cref{thm:det}\ref{thm:det:c} show
that the exact complexity is $n$ (one-sided) and $n + 1$ (two-sided), regardless of the convention at $x + y = 0$.
In the language of pseudorandom binary sequences, subtracting row $0$ of $T_N(f)$ from the remaining rows identifies
\cref{thm:rank}\ref{thm:rank:a} with the ``if'' direction of the lattice-profile characterization of
\citet[Theorem~22]{DorferMeidlWinterhof2004} at even lengths (see \citealp[Proposition~1]{GrunbergerWinterhof2025}); we
give a short, self-contained proof below.
\end{remark}

\subsection{Proofs of \texorpdfstring{\cref{thm:rank,thm:det}}{the rank and deterministic complexity theorems}}

\begin{lemma}\label{lem:rank-key}
Work over $\Ftwo$, and let $G(z) = \sum_{m \ge 1} s(m) z^m$ for a $2$-alternating function $f$. Let $K, M \ge 0$ be
integers and $Q, A \in \Ftwo[z]$ be polynomials of degree at most $K$ such that $z^M \mid (QG - A)$. If either
\textup{(i)} $M \ge 2K + 3$, or \textup{(ii)} $M \ge 2K + 1$ and $Q(1) = 0$, then $Q = 0$.
\end{lemma}

\begin{proof}
Over $\Ftwo$, squaring is linear and doubles exponents: $(\sum_m u_m z^m)^2 = \sum_m u_m z^{2m}$. Thus every polynomial
$P \in \Ftwo[z]$ decomposes uniquely into even and odd exponents as $P = p_0^2 + z p_1^2$, with $\deg p_0 \le (\deg P)/2$
and $\deg p_1 \le (\deg P - 1)/2$. Moreover, for $(u,v) \ne (0,0)$ in $\Ftwo[z]^2$,
\begin{equation}\label{eq:rank-qform}
  \deg (u^2 + uv + v^2) = 2 \max(\deg u, \deg v) ,
\end{equation}
because the leading term of $z^{2\max(\deg u,\deg v)}$ has coefficient $1$ when $\deg u \ne \deg v$ and
$1 + 1 + 1 = 1$ when $\deg u = \deg v$.

Splitting $G(z)$ into even and odd indices and using $s(2m) = s(m) + 1$ yields
$G(z) = G(z)^2 + \sum_{m \ge 1} z^{2m} + z\, O(z)^2$, where $O(z) = \sum_{m \ge 0} s(2m+1) z^m$. Multiplying by
$(1+z)^2 = 1 + z^2$ gives $(1+z^2)\sum_{m \ge 1} z^{2m} = z^2$, hence the functional equation
\begin{equation}\label{eq:rank-fe}
  (1+z)^2 (G + G^2) = z^2 + z\, W_0^2, \qquad W_0 \defeq (1+z)\, O .
\end{equation}
Now write $QG = A + z^M T$. Multiplying \eqref{eq:rank-fe} by $Q^2$ and substituting $Q^2 G = QA + z^M QT$ and
$Q^2 G^2 = A^2 + z^{2M} T^2$ shows that $\Phi \defeq (1+z)^2(QA + A^2) + z^2 Q^2$ satisfies
$\Phi \equiv z(Q W_0)^2 \pmod{z^M}$. Since $z(Q W_0)^2$ has only odd exponents, every even-exponent coefficient of $\Phi$
of degree $< M$ vanishes.

Decompose $A = a_0^2 + z a_1^2$ and $Q = q_0^2 + z q_1^2$, with $\deg a_0, \deg q_0 \le K/2$ and
$\deg a_1, \deg q_1 \le (K-1)/2$. Extracting the even-exponent part of $\Phi$ gives $\Phi_{\mathrm{even}} = \Psi^2$, where,
setting $b_0 = a_0 + q_0$ and $b_1 = a_1 + q_1$,
\begin{align}
  \Psi &= (1+z)(a_0 q_0 + z a_1 q_1 + A) + z Q = (1+z)(a_0 b_0 + z a_1 b_1) + z (a_0 + b_0)^2 + z^2 (a_1 + b_1)^2
          \label{eq:rank-psi1}\\
       &= a_0 b_0 + z \bigl( a_0^2 + a_0 b_0 + b_0^2 + a_1 b_1 \bigr) + z^2 \bigl( a_1^2 + a_1 b_1 + b_1^2 \bigr).
          \label{eq:rank-psi2}
\end{align}
By \eqref{eq:rank-psi2}, $\deg \Psi \le K + 1$, and writing $\Psi = \sum_{j=0}^{K+1} \psi_j z^j$, we have $\psi_j = 0$
whenever $2j < M$. Under (i), $2(K+1) < M$ forces $\Psi = 0$; under (ii), $2K < M$ leaves $\Psi = \psi_{K+1} z^{K+1}$,
and evaluating \eqref{eq:rank-psi1} at $z = 1$ gives $\psi_{K+1} = \Psi(1) = q_0(1)^2 + q_1(1)^2 = Q(1) = 0$. Thus
$\Psi = 0$ in both cases.

Finally, put $d_0 = \max(\deg a_0, \deg b_0)$ and $d_1 = \max(\deg a_1, \deg b_1)$. In \eqref{eq:rank-psi2}, the four
pieces $t_0 = a_0 b_0$, $t_1 = z(a_0^2 + a_0 b_0 + b_0^2)$, $t_2 = z a_1 b_1$, and $t_3 = z^2(a_1^2 + a_1 b_1 + b_1^2)$
satisfy $\deg t_0 \le 2d_0$, $\deg t_2 \le 2d_1 + 1$, while by \eqref{eq:rank-qform}, $\deg t_1 = 2d_0 + 1$ if
$(a_0,b_0) \ne (0,0)$ and $\deg t_3 = 2d_1 + 2$ if $(a_1,b_1) \ne (0,0)$. Since $2d_0 + 1$ is odd and $2d_1 + 2$ is
even, whichever of $t_1, t_3$ has the larger degree strictly dominates the remaining three terms unless
$a_0 = b_0 = a_1 = b_1 = 0$. Hence $\Psi = 0$ forces $Q = (a_0+b_0)^2 + z(a_1+b_1)^2 = 0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rank}]
\emph{Part \ref{thm:rank:a}.} The case $N = 1$ is trivial. Let $N \ge 2$, put $k = N - 2$, and suppose $v \in \Ftwo^N$
satisfies $T_N(f) v = 0$, meaning $v_0 + \sum_{y=1}^{N-1} v_y s(x+y) = 0$ for all $x \in [N]$. Set
$Q(z) = \sum_{y=1}^{N-1} v_y z^{N-1-y}$ ($\deg Q \le k$). For $k+1 \le e \le 2k+2$ (writing $e = N - 1 + x$ with
$x \in [N]$), the coefficient of $z^e$ in $QG$ is $\sum_{y=1}^{N-1} v_y s(x+y) = v_0$, so
$QG = A_0 + v_0(z^{k+1} + \dots + z^{2k+2}) + z^{2k+3} T_0$ with $\deg A_0 \le k$. Multiplying by $1 + z$ collapses the
run of powers to $z^{k+1} + z^{2k+3}$, giving $\widetilde{Q} G \equiv \widetilde{A} \pmod{z^{2k+3}}$ with
$\widetilde{Q} = (1+z)Q$, $\widetilde{A} = (1+z)A_0 + v_0 z^{k+1}$, $\deg\widetilde{Q}, \deg\widetilde{A} \le k+1$, and
$\widetilde{Q}(1) = 0$. \Cref{lem:rank-key}\,(ii) with $K = k+1$ and $M = 2k+3$ forces $\widetilde{Q} = 0$, hence
$Q = 0$ and $v_1 = \dots = v_{N-1} = 0$, which in turn forces $v_0 = 0$.

\emph{Part \ref{thm:rank:b}.} Lift $T_N(f)$ to the $\{0,1\}$-matrix $T \in \Z^{N \times N}$; by \ref{thm:rank:a},
$\det T \equiv 1 \pmod 2$, so $\det T \ne 0$. For $1 \le y \le N-1$, column $h_y$ of $\Hank_N(f)$ satisfies
$h_y = \mathbf{1} - 2 t_y$ (independent of $f(0)$ since $x + y \ge 1$), where $t_y$ is column $y$ of $T$. Subtracting
$\mathbf{1}$ from columns $1, \dots, N-1$ gives $\det[\mathbf{1} \mid h_1 \mid \dots \mid h_{N-1}] = (-2)^{N-1}\det T
\ne 0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:det}]
\emph{Part \ref{thm:det:a}.} Assume $N \ge 2$ ($N = 1$ is vacuous). For $1 \le y \le N-1$, column $y$ of $P_-$ is the
$\{0,1\}$-vector $t_y = (s(x+y))_{x\in[N]}$ and column $y$ of $P_+$ is $\mathbf{1} - t_y$. Modulo $2$, the vectors
$\mathbf{1}, t_1, \dots, t_{N-1}$ are linearly independent over $\Ftwo$ by \cref{thm:rank}\ref{thm:rank:a}. Hence both
$\{t_1, \dots, t_{N-1}\}$ and $\{\mathbf{1} + t_1, \dots, \mathbf{1} + t_{N-1}\}$ are linearly independent over $\Ftwo$
(any nonempty sum $\sum_{y \in Y}(\mathbf{1} + t_y) = (\abs{Y}\bmod 2)\mathbf{1} + \sum_{y \in Y} t_y$ is nontrivial).
Since an integer matrix whose mod-$2$ reduction has full column rank has an odd maximal minor, columns $1, \dots, N-1$
of both $P_-$ and $P_+$ are linearly independent over $\R$.

\emph{Part \ref{thm:det:b}.} A partition of $[N]^2$ into $r = r_+ + r_-$ nonempty $f$-monochromatic rectangles writes
$P_+$ as a sum of $r_+$ rank-$1$ indicator matrices $\ind_{A_j}\ind_{B_j}\T$ and $P_-$ as a sum of $r_-$ such matrices;
subadditivity of rank and \ref{thm:det:a} give $r \ge \rank P_+ + \rank P_- \ge 2N - 2$.

\emph{Part \ref{thm:det:c}.} Sending $x$ ($n$ bits) and replying with $f(x+y)$ ($1$ bit) gives $\Dcc(F) \le n + 1$.
Conversely, by \cref{fact:rect}, a protocol of cost $c$ partitions $[N]^2$ ($N = 2^n$) into $r \le 2^c$ monochromatic
rectangles. For $n \ge 2$, \ref{thm:det:b} gives $2^c \ge 2N - 2 > N = 2^n$, so $c \ge n + 1$. For $n = 1$,
$F$ on $[2]^2$ has $(0,1)$ and $(1,0)$ equal to $f(1)$ and $(1,1)$ equal to $f(2) = -f(1)$, so $(0,1)$, $(1,0)$, and
$(1,1)$ must lie in three distinct monochromatic rectangles, forcing $2^c \ge 3$ and $c \ge 2 = n + 1$.
\end{proof}

\subsection{Why \texorpdfstring{$2$}{2}-alternation fails for randomized protocols: a pretentious separation}
\label{sec:pretentious}

\Cref{thm:det} applies to \emph{every} $2$-alternating function, independent of its behavior at odd integers. The next
proposition shows that even if we additionally insist on complete multiplicativity, $2$-alternation does not prevent an
exponential drop in randomized communication complexity when the function mimics a Dirichlet character.

\begin{proposition}[Pretentious $2$-alternating functions]\label{prop:pretentious}
Let $q \ge 3$ be a prime with $q \equiv \pm 3 \pmod 8$, so that the Legendre symbol $\chi_q(m) = (\frac{m}{q})$
satisfies $\chi_q(2) = -1$. Let $g_q : \N \to \{-1,+1\}$ be the completely multiplicative function defined on primes by
$g_q(q) = -1$ and $g_q(p) = \chi_q(p)$ for all primes $p \ne q$, put $g_q(0) \defeq 1$, and define
$G_{q,n}(x,y) = g_q(x+y)$ on $[2^n] \times [2^n]$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{prop:pret:a} $g_q$ is completely multiplicative and $2$-alternating, hence $\Dcc(G_{q,n}) = n + 1$ and
  $\Dcc^{1}(G_{q,n}) = n$ for every $n \ge 1$.
\item\label{prop:pret:b} For every $N \ge q$, the arithmetic rectangle $A = \{x \in [N] : x \equiv 0 \pmod q\}$ and
  $B = \{y \in [N] : y \equiv 1 \pmod q\}$ is $+1$-monochromatic for $g_q(x+y)$, so
  $\discAP([g_q(x+y)]_{x,y \in [N]}) \ge \floor{N/q}^2 / N^2 = q^{-2} - O(1/N)$.
\item\label{prop:pret:c} For every $n \ge 1$, $\Rpub_{1/3}(G_{q,n}) \le \ceil{\log_2 q} + O(\log n)$, with an absolute
  implied constant.
\end{enumerate}
\end{proposition}

\begin{proof}
Every $m \ge 1$ writes uniquely as $m = q^k m'$ with $k = v_q(m) \ge 0$ and $q \nmid m'$. By complete multiplicativity,
$g_q(m) = (-1)^k \chi_q(m')$, and $g_q(2m) = g_q(2) g_q(m) = \chi_q(2) g_q(m) = -g_q(m)$, giving \ref{prop:pret:a} via
\cref{thm:det,prop:onesided}. For \ref{prop:pret:b}, every $(x,y) \in A \times B$ has $x + y \equiv 1 \pmod q$, so
$k = 0$ and $g_q(x+y) = \chi_q(1) = +1$, while $\abs{A}, \abs{B} \ge \floor{N/q}$.

For \ref{prop:pret:c}, Alice and Bob first exchange $2$ bits ($\ind_{x=0}$ and $\ind_{y=0}$) to handle $x + y = 0$, where
$g_q(0) = 1$. Now assume $1 \le x + y < 2^{n+1}$, and put $L = \floor{(n+1)/\log_2 q} + 1 \le n + 2$, so $q^L > x + y$.
For each $0 \le j \le L$, since $0 \le (x \bmod q^j) + (y \bmod q^j) < 2q^j$, we have $q^j \mid (x+y)$ if and only if
$a_j \defeq x \bmod q^j$ equals $b_j \defeq (-y) \bmod q^j$. This predicate holds for $0 \le j \le k \defeq v_q(x+y)$
and fails for $k < j \le L$. Using public-coin inner-product hashing to test $a_j = b_j$ at constant error per step,
noisy binary search over $\{0, \dots, L\}$ \citep[Theorem~3.2]{FeigePelegRaghavanUpfal1994} identifies $k = v_q(x+y)$
with error probability at most $1/3$ using $O(\log(L+1)) = O(\log n)$ bits. (Even elementary noiseless binary search
with $\ceil{\log_2(L+1)}$ equality tests each amplified to error $\le 1/(3\ceil{\log_2(L+1)})$ already gives
$\ceil{\log_2 q} + O(\log n \log\log n)$ bits.) Once $k$ is found, $(x \bmod q^k) + (y \bmod q^k)$ equals $0$ if
$a_k = 0$ and $q^k$ if $a_k \ne 0$, so $m' = (x+y)/q^k = \floor{x/q^k} + \floor{y/q^k} + \ind_{a_k \ne 0}$. Alice sends
$(\floor{x/q^k} + \ind_{a_k \ne 0}) \bmod q$ ($\ceil{\log_2 q}$ bits), and Bob computes $m' \bmod q$ and replies with
$(-1)^k \chi_q(m')$ ($1$ bit).
\end{proof}

% --- END sections/4_rank.tex ---
% --- BEGIN sections/5_upper.tex ---
\section{Zero-free strips give discrepancy bounds and communication lower bounds}
\label{sec:upper}

This section converts zero-free half-planes of Dirichlet $L$-functions into communication lower bounds for \LS{}. The
argument proceeds in three steps. First, the convolution identity $\lio=\mu*\ind_{\mathrm{squares}}$ expresses any
exponential sum of $\lio$ as a short sum of rescaled exponential sums of $\mu$, transferring Davenport's unconditional
bound (\cref{thm:Dav}) and the conditional Baker--Harman--Zhang bound (\cref{thm:BH}) from $\mu$ to $S_N$. Second, the
Hankel lemma (\cref{thm:hankel}) turns bounds on $S_N$ into bounds on $\norm{\Hank_N}$, rectangle sums, and
$\disc(\Hank_N)$ (\cref{thm:expsum}). Third, Cauchy--Schwarz across the rectangle partition of a protocol yields our
basic public-coin inequality, while the theorems of Forster, Paturi--Simon, and Linial--Shraibman yield the sign-rank,
unbounded-error, and quantum bounds (\cref{thm:cc}).

\subsection{Exponential sums, spectral norm, and discrepancy}

\begin{theorem}\label{thm:expsum}
Let $S_N$ be as in \eqref{eq:SN} and $\bh(\Theta)$ be the Baker--Harman--Zhang exponent \eqref{eq:bh}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:expsum:a} \textup{(Unconditional.)} For every $A>0$ there is $C_A$ such that for all $N\ge2$:
  \[
    S_N\le C_AN(\log N)^{-A},\qquad
    \norm{\Hank_N}\le C_AN(\log N)^{-A},\qquad
    \disc(\Hank_N)\le C_A(\log N)^{-A}.
  \]
\item\label{thm:expsum:b} \textup{(Zero-free strip.)} Let $1/2\le\Theta<1$ and assume $\ZF(\Theta)$. For every $\eps>0$
  there is $C=C(\eps,\Theta)$ such that for all $N\ge1$ and all $A,B\subseteq[N]$:
  \[
    S_N\le CN^{\bh(\Theta)+\eps},\qquad
    \norm{\Hank_N}\le CN^{\bh(\Theta)+\eps},
  \]
  \[
    \abs*{\sum_{x\in A,\,y\in B}\lio(x+y)}\le CN^{\bh(\Theta)+\eps}\sqrt{\abs{A}\abs{B}},
    \qquad
    \disc(\Hank_N)\le CN^{\bh(\Theta)-1+\eps}.
  \]
\item\label{thm:expsum:c} \textup{(GRH.)} Assume GRH ($\ZF(1/2)$). For every $\eps>0$ there is $C(\eps)$ such that
  $\norm{\Hank_N}\le C(\eps)N^{3/4+\eps}$ and $\disc(\Hank_N)\le C(\eps)N^{-1/4+\eps}$ for all $N\ge1$.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} Every integer $m \ge 1$ factors uniquely as $m = d^2 k$ with $k$ squarefree, decomposing the
exponential sum of $\lio$ up to $x$ into the sum over $d \le \sqrt x$ of the exponential sum of $\mu$ up to $x/d^2$ at
frequency $d^2\alpha$. Any power bound $y^{\beta}$ with $\beta > 1/2$ survives summation over $d$ because
$\sum_{d\ge1} d^{-2\beta} < \infty$, giving \ref{thm:expsum:b} from \cref{thm:BH}; splitting at $d = x^{1/4}$ preserves
Davenport's logarithmic saving in \ref{thm:expsum:a}. \Cref{thm:hankel} then bounds $\norm{\Hank_N}$, rectangle sums,
and $\disc(\Hank_N)$.

\begin{proof}
\textbf{Step 1 (Convolution transfer from $\mu$ to $\lio$).}
For every $m\ge1$,
\begin{equation}\label{eq:upper-conv}
  \lio(m)=\sum_{d\ge1,\ d^2\mid m}\mu(m/d^2).
\end{equation}
Indeed, both sides are multiplicative functions of $m$ \citep[Section~2.1]{MontgomeryVaughan2007}, and at a prime power
$m = p^k$ ($k\ge1$) the right-hand side $\sum_{0\le j\le k/2}\mu(p^{k-2j})$ has a single nonzero summand: $j = k/2$
(value $+1$) when $k$ is even, and $j = (k-1)/2$ (value $-1$) when $k$ is odd, matching $\lio(p^k) = (-1)^k$.
Setting $L(x,\alpha)=\sum_{1\le m\le x}\lio(m)\e(m\alpha)$ and $M(x,\alpha)=\sum_{1\le n\le x}\mu(n)\e(n\alpha)$ for
$x\ge1$, substituting \eqref{eq:upper-conv} with $m=d^2k$ gives
\begin{equation}\label{eq:upper-transfer}
  L(x,\alpha)=\sum_{1\le d\le\sqrt x}M(x/d^2,d^2\alpha).
\end{equation}

\medskip\noindent\textbf{Step 2 (Proof of \ref{thm:expsum:b} and \ref{thm:expsum:c}).}
Assume $\ZF(\Theta)$, fix $\eps>0$, put $b=\bh(\Theta)\ge3/4$, and let $c=c(\eps,\Theta)$ be the constant of
\cref{thm:BH} at $a=\Theta$. Applying \cref{thm:BH} to each summand in \eqref{eq:upper-transfer} gives, for $x\ge1$,
\[
  \abs{L(x,\alpha)}\le\sum_{1\le d\le\sqrt x}c\,(x/d^2)^{b+\eps}
  \le c\,\zeta(3/2)\,x^{b+\eps},
\]
since $2b+2\eps > 3/2$. As $\lio(0)=1$, we have $\sum_{m=0}^{2N-2}\lio(m)\e(m\alpha)=1+L(2N-2,\alpha)$ for $N\ge2$.
When $\eps\le 1-b$, $2^{b+\eps}\le 2$ gives $S_N\le(1+2c\,\zeta(3/2))N^{b+\eps}$; when $\eps>1-b$, the trivial bound
$S_N\le 2N-1\le 2N^{b+\eps}$ holds; and $S_1=1$. Thus $S_N\le CN^{b+\eps}$ for all $N\ge1$ with $C=2+2c\,\zeta(3/2)$.
Applying \cref{thm:hankel}\ref{thm:hankel:a}--\ref{thm:hankel:c} to $f=\lio$ completes \ref{thm:expsum:b}, and
specializing to $\Theta=1/2$ ($\bh(1/2)=3/4$) yields \ref{thm:expsum:c}.

\medskip\noindent\textbf{Step 3 (Proof of \ref{thm:expsum:a}).}
Fix $A>0$, let $c_A$ be the constant of \cref{thm:Dav}, and for $x\ge16$ split \eqref{eq:upper-transfer} at
$D=x^{1/4}\ge2$. For $1\le d\le D$, we have $x/d^2\ge x^{1/2}\ge4$ and $\log(x/d^2)\ge\tfrac12\log x$, so
\cref{thm:Dav} bounds this range by $\sum_{d\le D} 2^A c_A x d^{-2}(\log x)^{-A}\le 2^A\zeta(2)c_A\,x(\log x)^{-A}$.
For $d>D$, the trivial bound $\abs{M(x/d^2,\cdot)}\le x/d^2$ and $\sum_{d>D} d^{-2}\le 1/\floor{D}\le 2/D$ bound the
tail by $2x^{3/4}\le 2k_A\,x(\log x)^{-A}$, where $k_A=\sup_{x\ge16}x^{-1/4}(\log x)^A<\infty$.
Hence $\abs{L(x,\alpha)}\le c'_A x(\log x)^{-A}$ for $x\ge16$ with $c'_A=2^A\zeta(2)c_A+2k_A$. Taking $x=2N-2$ for
$N\ge9$ (and bounding $2\le N\le8$ directly via $k'_A=\sup_{N\ge2}(\log N)^A/N$) yields $S_N\le C_AN(\log N)^{-A}$ with
$C_A=2c'_A+15k'_A$ for all $N\ge2$, and \cref{thm:hankel} gives the norm and discrepancy bounds.
\end{proof}

\subsection{Communication lower bounds}

Recall that $F_n(x,y)=\lio(x+y)$ on $[2^n]\times[2^n]$ has communication matrix $\Hank_N$ ($N=2^n$), and write
$\kappa = \kappa(\Theta) \defeq 1-\bh(\Theta) \in (0, 1/4]$ for $1/2 \le \Theta < 1$, with $\kappa(1/2)=1/4$.

\begin{theorem}\label{thm:cc}
Let $n\ge1$ and $N=2^n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:cc:a} \textup{(Basic public-coin inequality, unconditional.)} For every $0\le\delta<1/2$,
  \[
    \Rpub_\delta(F_n)\ge2\log_2\bigl((1-2\delta)N/S_N\bigr).
  \]
\end{enumerate}
Let $1/2\le\Theta<1$ and assume $\ZF(\Theta)$. For every $\eps>0$ there is a constant $C=C(\eps,\Theta)\ge1$ such that
for every $n\ge1$ ($N=2^n$):
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item\label{thm:cc:b} $\signrank(\Hank_N)\ge N^{\kappa-\eps}/C$;
\item\label{thm:cc:c} $\Ucc(F_n)\ge(\kappa-\eps)n-C$;
\item\label{thm:cc:d} for every $0\le\delta<1/2$,
  $\Rpub_\delta(F_n)\ge(2\kappa-\eps)n-2\log_2\bigl(C/(1-2\delta)\bigr)$, and in particular
  $\Rpub_{1/3}(F_n)\ge(2\kappa-\eps)n-2\log_2(3C)$;
\item\label{thm:cc:e} $\Qent_{1/3}(F_n)\ge(\kappa-\eps)n-C$.
\end{enumerate}
Moreover, unconditionally:
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item\label{thm:cc:f} for every real $a>0$ there is $K_a\ge1$ such that for every $n\ge1$ and every $0\le\delta<1/2$,
  \[
    \Rpub_\delta(F_n)\ge a\log_2 n-2\log_2\bigl(K_a/(1-2\delta)\bigr).
  \]
\end{enumerate}
In particular, under GRH ($\Theta=1/2$, $\kappa=1/4$), for every $\eps>0$ there is $C=C(\eps,1/2)\ge1$ such that
$\signrank(\Hank_N)\ge N^{1/4-\eps}/C$, $\Ucc(F_n)\ge(1/4-\eps)n-C$, $\Rpub_{1/3}(F_n)\ge(1/2-\eps)n-2\log_2(3C)$, and
$\Qent_{1/3}(F_n)\ge(1/4-\eps)n-C$ for all $n\ge1$.
\end{theorem}

\noindent\emph{Proof idea.} Averaging over the public coins fixes a deterministic protocol of cost $c$ achieving
correlation at least $(1-2\delta)N^2$ with $F_n$. Bounding each of its $m\le 2^c$ leaf rectangles via
\cref{thm:hankel}\ref{thm:hankel:b} and applying Cauchy--Schwarz across the partition yields \ref{thm:cc:a}. Combining
\cref{thm:expsum} with \ref{thm:cc:a} and \cref{thm:Forster,thm:PS,thm:LS} yields \ref{thm:cc:b}--\ref{thm:cc:f}.

\begin{proof}
\textbf{Step 1 (Proof of \ref{thm:cc:a}).}
Take any public-coin protocol of cost $c$ for $F_n$ with worst-case error at most $\delta$ (mapping any output outside
$\{-1,+1\}$ to $+1$ without increasing cost or error). For each $(x,y)\in[N]^2$,
$\E_\pi[F_n(x,y)\pi(x,y)] = 1 - 2\Pr_\pi[\pi(x,y)\ne F_n(x,y)] \ge 1 - 2\delta$. By linearity of expectation, some
deterministic protocol $\pi$ in the support has $\sum_{x,y\in[N]} F_n(x,y)\pi(x,y) \ge (1-2\delta)N^2$. By
\cref{fact:rect}, $\pi$ partitions $[N]^2$ into $m\le 2^c$ disjoint rectangles $R_j = A_j \times B_j$ with constant
outputs $l_j\in\{-1,+1\}$. Applying \cref{thm:hankel}\ref{thm:hankel:b} and Cauchy--Schwarz over $\sum_j\abs{A_j}\abs{B_j}=N^2$,
\[
  (1-2\delta)N^2
  \le \sum_{j=1}^m \abs*{\sum_{x\in A_j,\,y\in B_j}\lio(x+y)}
  \le S_N\sum_{j=1}^m \sqrt{\abs{A_j}\abs{B_j}}
  \le S_N\Bigl(m\sum_{j=1}^m\abs{A_j}\abs{B_j}\Bigr)^{1/2}
  \le 2^{c/2}N\,S_N .
\]
Note $S_N \ge (\int_0^1 \abs{\sum_{m=0}^{2N-2}\lio(m)\e(m\alpha)}^2 d\alpha)^{1/2} = \sqrt{2N-1} > 0$, so dividing by
$N S_N$ and taking binary logarithms gives \ref{thm:cc:a}.

\medskip\noindent\textbf{Step 2 (Proof of \ref{thm:cc:b}--\ref{thm:cc:e}).}
Assume $\ZF(\Theta)$ and fix $\eps>0$. By \cref{thm:expsum}\ref{thm:expsum:b} applied at $\eps$ and $\eps/2$, there are
constants $C_3=C_3(\eps,\Theta)\ge1$ and $C'_3=C_3(\eps/2,\Theta)\ge1$ such that $\norm{\Hank_N}\le C_3 N^{1-\kappa+\eps}$,
$\disc(\Hank_N)\le C_3 N^{-\kappa+\eps}$, and $S_N\le C'_3 N^{1-\kappa+\eps/2}$ for all $N\ge1$. Then:
\begin{itemize}[leftmargin=2em]
\item \Cref{thm:Forster} gives $\signrank(\Hank_N)\ge N/\norm{\Hank_N}\ge N^{\kappa-\eps}/C_3$;
\item \Cref{thm:PS} gives $\Ucc(F_n)\ge(\kappa-\eps)n-\log_2 C_3 - c_{\mathrm{PS}}$;
\item Part \ref{thm:cc:a} gives $\Rpub_\delta(F_n)\ge 2\log_2((1-2\delta)N^{\kappa-\eps/2}/C'_3) =
  (2\kappa-\eps)n - 2\log_2(C'_3/(1-2\delta))$;
\item Since $\disc_{\min}(\Hank_N)\le\disc(\Hank_N)$, \cref{thm:LS} at $\delta=1/3$ gives
  $\Qent_{1/3}(F_n)\ge(\kappa-\eps)n-\log_2(3C_3)-c_{\mathrm{LS}}$.
\end{itemize}
Setting $C=\max(C_3,C'_3,\log_2 C_3+c_{\mathrm{PS}},\log_2(3C_3)+c_{\mathrm{LS}},1)$ yields \ref{thm:cc:b}--\ref{thm:cc:e}.

\medskip\noindent\textbf{Step 3 (Proof of \ref{thm:cc:f}).}
By \cref{thm:expsum}\ref{thm:expsum:a} with exponent $a/2$, there is $C'\ge1$ with $S_N\le C'N(\log N)^{-a/2}$ for all
$N\ge2$. Substituting $\log N = n\log 2 > n/2$ into \ref{thm:cc:a} gives $\Rpub_\delta(F_n)\ge a\log_2 n -
2\log_2(2^{a/2}C'/(1-2\delta))$, proving \ref{thm:cc:f} with $K_a = 2^{a/2}C'$.
\end{proof}

\begin{remark}[Unconditional bounds for quantum, unbounded-error, and effective regimes]\label{rem:upper-uncond}
Combining \cref{thm:expsum}\ref{thm:expsum:a} ($A = a$) with \cref{thm:Forster,thm:PS,thm:LS} yields the remaining
unconditional entries of \cref{tab:results}: for every $a > 0$, $\signrank(\Hank_N) \ge (\log 2)^a n^a / C_a$,
$\Ucc(F_n) \ge a\log_2 n - O_a(1)$, and $\Qent_{1/3}(F_n) \ge a\log_2 n - O_a(1)$. Because Davenport's theorem invokes
Siegel's theorem on exceptional real zeros when $A > 1$, the constant $C_a$ is ineffective for $a > 1$ (for $\Qent$ and
$\Ucc$) and $a > 2$ (for $\Rpub$). At the single-logarithm scale, however, \citet{RivatSarkozyStewart1999} establish an
\emph{effective} bound $S_N \le C_{\mathrm{eff}} N / \log N$ (using Montgomery--Vaughan on minor arcs and a Selberg-type
formula on major arcs), which via \cref{thm:hankel}\ref{thm:hankel:a} and \cref{thm:cc}\ref{thm:cc:a} gives effective
unconditional bounds $\Rpub_{1/3}(F_n) \ge 2\log_2 n - O_{\mathrm{eff}}(1)$, $\Qent_{1/3}(F_n) \ge \log_2 n -
O_{\mathrm{eff}}(1)$, $\Ucc(F_n) \ge \log_2 n - O_{\mathrm{eff}}(1)$, and $\signrank(\Hank_N) \ge c_{\mathrm{eff}}\, n$.
\end{remark}

\begin{remark}[Ceiling of the basic inequality]\label{rem:upper-tight}
By \cref{prop:floor} and \cref{thm:hankel}\ref{thm:hankel:c}, $S_N \ge N\,\disc(\Hank_N) \ge N^{1/2}/(4\sqrt3)$, so the
right-hand side of \cref{thm:cc}\ref{thm:cc:a} never exceeds $n + 2\log_2(4\sqrt3)$. Moreover, any proof of a linear
lower bound via uniform discrepancy (or spectral norm) must establish $\ZF(1-c)$ for some $c > 0$ (\cref{thm:converse}).
\end{remark}

% --- END sections/5_upper.tex ---
% --- BEGIN sections/6_converse.tex ---
\section{The converse: small discrepancy forces a zero-free half-plane}\label{sec:converse}

This section establishes the converse direction: if the uniform discrepancy of $\Hank_{2^n}$ decays exponentially as
$\disc(\Hank_{2^n}) \le 2^{-cn}$ ($0 < c \le 1/2$) for all large $n$, then no Dirichlet $L$-function of any modulus has
a zero in the half-plane $\Re s > 1 - c$ (\cref{thm:converse}).

The mechanism is a two-dimensional, all-moduli counterpart of the classical theorem that power cancellation in
$\sum_{m \le x} \mu(m)$ continues $1/\zeta(s)$ analytically \citep[Theorem~14.25\,(C)]{Titchmarsh1986}. Products of
intervals, and more generally arithmetic rectangles of modulus $q$, are combinatorial rectangles, so $\disc(\Hank_N)$
controls their sums. Weighting residue classes modulo $q$ by a character $\chi$ converts sums of $\lio(x+y)$ on
arithmetic rectangles into sums of $\chi(x+y)\lio(x+y)$ on square and near-square interval rectangles $[M] \times [Y]$
($Y \in \{M, M+1\}$). Each such rectangle sum is a second difference of the Riesz mean
$R(u) = \sum_{0 \le m < u} (u-m)_+ \chi(m)\lio(m)$, and a doubling induction propagates $\abs{T(M,Y)} \ll M^{2-c}$ to
$\abs{R(u)} \ll u^{2-c}$ with zero loss in the exponent (\cref{lem:converse-mellin}). Taking the Mellin transform
continues $\sum_{m \ge 1} \chi(m)\lio(m) m^{-s} = L(2s,\chi^2)/L(s,\chi)$ to $\Re s > 1 - c$, excluding zeros of
$L(s,\chi)$ when $c \le 1/2$ and colliding with the pole of $\zeta(2s)$ at $s = 1/2$ when $c > 1/2$.

\begin{definition}[Arithmetic-rectangle bound]\label{def:APq}
For an integer $q \ge 1$ and reals $0 < c < 1$ and $C_0 \ge 1$, let $\AP(q,c,C_0)$ denote the statement that for every
integer $M \ge 1$, every $Y \in \{M, M+1\}$, and all $a, b \in \Z$,
\begin{equation}\label{eq:converse-AP}
  \abs*{\sum_{\substack{x \in [M],\ y \in [Y] \\ x \equiv a,\ y \equiv b \ (\mathrm{mod}\ q)}} \lio(x+y)}
  \;\le\; C_0\,(M+1)^{2-c}.
\end{equation}
\end{definition}

\begin{theorem}[Converse]\label{thm:converse}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item\label{thm:converse:a} Let $q \ge 1$ be an integer, let $0 < c \le 1/2$ and $C_0 \ge 1$, and assume
    $\AP(q,c,C_0)$. Then for every Dirichlet character $\chi$ modulo $q$, $L(s,\chi)$ has no zero in $\Re s > 1-c$.
  \item\label{thm:converse:b} Let $0 < c \le 1/2$ and $n_0 \ge 1$. If $\disc(\Hank_{2^n}) \le 2^{-cn}$ for every integer
    $n \ge n_0$, then $\AP(q,c,4^{n_0})$ holds for every $q \ge 1$, and hence $\ZF(1-c)$ holds.
  \item\label{thm:converse:c} \textup{(Interval rectangles, $q=1$.)} If there exist $0 < c \le 1/2$ and $C_0 \ge 1$ such
    that $\abs*{\sum_{x\in[M],\,y\in[Y]} \lio(x+y)} \le C_0 (M+1)^{2-c}$ for all $M \ge 1$ and $Y \in \{M,M+1\}$, then
    $\zeta(s)$ has no zero with $\Re s > 1-c$.
  \item\label{thm:converse:d} \textup{(Unconditional square-root barrier on interval rectangles.)} For every
    $1/2 < c < 1$ and every $C_0 \ge 1$, $\AP(1,c,C_0)$ is false. Equivalently, for every $\delta > 0$,
    \[
      \sup_{\substack{M \ge 1,\ Y \in \{M,M+1\}}}
      \frac{\abs*{\sum_{x\in[M],\,y\in[Y]} \lio(x+y)}}{(M+1)^{3/2-\delta}} \;=\; \infty .
    \]
\end{enumerate}
\end{theorem}

We isolate the doubling-and-Mellin step for an arbitrary bounded sequence $f$ so that it also applies directly to the
M\"obius function and character twists in \cref{sec:mobius-twist}.

\begin{lemma}[From interval rectangles to analytic continuation]\label{lem:converse-mellin}
Let $f : \Z_{\ge 0} \to \C$ satisfy $\abs{f(m)} \le 1$ for all $m \ge 0$. Suppose there exist $0 < c < 1$ and
$B_0 \ge 1$ such that
\begin{equation}\label{eq:converse-Tbound}
  \abs{T_f(M,Y)} \;\le\; B_0\,(M+1)^{2-c} \qquad\text{for all } M \ge 1 \text{ and } Y \in \{M, M+1\},
\end{equation}
where $T_f(M,Y) \defeq \sum_{x \in [M], y \in [Y]} f(x+y)$. Then the Dirichlet series
$D_f(s) = \sum_{m \ge 1} f(m) m^{-s}$ extends analytically from $\Re s > 1$ to the half-plane $\Re s > 1 - c$.
\end{lemma}

\begin{proof}
\textbf{Step 1 (Rectangle identity).}
For real $u \ge 0$, define the Riesz mean $R(u) = \sum_{m \ge 0} (u-m)_+ f(m)$, where $t_+ = \max(t,0)$; thus
$R(0) = 0$ and $R(1) = f(0)$. For integers $1 \le M \le Y$ and $m \ge 0$, the number $w(m)$ of pairs
$(x,y) \in [M] \times [Y]$ with $x + y = m$ is $\#\{x \in \Z : \max(0, m-Y+1) \le x \le \min(M-1, m)\}$, which equals
$m + 1$ on $[0, M-1]$, $M$ on $[M-1, Y-1]$, $M+Y-1-m$ on $[Y-1, M+Y-2]$, and $0$ for $m \ge M+Y-1$. In all four ranges,
\[
  w(m) = (M+Y-1-m)_+ - (M-1-m)_+ - (Y-1-m)_+ .
\]
Multiplying by $f(m)$ and summing over $m \ge 0$ gives $T_f(M,Y) = R(M+Y-1) - R(M-1) - R(Y-1)$, so for $Y = M$ and
$Y = M + 1$:
\begin{equation}\label{eq:converse-doubling}
  R(2M-1) = 2R(M-1) + T_f(M,M), \qquad R(2M) = R(M-1) + R(M) + T_f(M,M+1).
\end{equation}

\medskip\noindent\textbf{Step 2 (Doubling induction).}
Put $K = B_0 / (1 - 2^{c-1}) \ge B_0 \ge 1$, so $2^{c-1} K + B_0 = K$. We prove $\abs{R(u)} \le K u^{2-c}$ for all
integers $u \ge 0$ by strong induction. The base cases $u = 0$ ($R(0) = 0$) and $u = 1$ ($\abs{R(1)} = \abs{f(0)} \le 1
\le K$) hold. For $u \ge 2$:
\begin{itemize}[leftmargin=2em]
\item If $u = 2M - 1$ ($M \ge 2$), then $M + 1 \le u$, so $\abs{T_f(M,M)} \le B_0 u^{2-c}$, while by induction
  $\abs{2R(M-1)} \le 2K(M-1)^{2-c} = 2^{c-1}K(2M-2)^{2-c} \le 2^{c-1}K u^{2-c}$; \eqref{eq:converse-doubling} gives
  $\abs{R(u)} \le K u^{2-c}$.
\item If $u = 2M$ ($M \ge 1$), then $M + 1 \le u$, so $\abs{T_f(M,M+1)} \le B_0 u^{2-c}$, while by induction
  $\abs{R(M-1)} + \abs{R(M)} \le 2K M^{2-c} = 2^{c-1}K u^{2-c}$; \eqref{eq:converse-doubling} again gives
  $\abs{R(u)} \le K u^{2-c}$.
\end{itemize}
Since $R$ is affine on each interval $[k, k+1]$ ($k \in \Z_{\ge 0}$), $R$ is continuous on $[0,\infty)$, and for real
$u \ge 1$ (putting $k = \floor{u}$, so $k + 1 \le 2u$) we obtain $\abs{R(u)} \le K(k+1)^{2-c} \le 4K u^{2-c}$.

\medskip\noindent\textbf{Step 3 (Mellin continuation).}
For $\Re s = \sigma > 1$, substituting $R(u) = \sum_{m \ge 0} (u-m)_+ f(m)$ into $I(s) \defeq \int_1^\infty R(u) u^{-s-2}\,du$
and applying Fubini's theorem (justified by $\int_1^\infty u^{-\sigma-1}\,du + \sum_{m\ge1} \int_m^\infty (u-m)
u^{-\sigma-2}\,du = \frac{1}{\sigma} + \frac{\zeta(\sigma)}{\sigma(\sigma+1)} < \infty$) yields
\[
  I(s) = \frac{f(0)}{s} + \frac{D_f(s)}{s(s+1)} \qquad (\Re s > 1).
\]
By Step 2, $\abs{R(u) u^{-s-2}} \le 4K u^{-c-\sigma}$ for $u \ge 1$, so as $U \to \infty$ the entire functions
$s \mapsto \int_1^U R(u) u^{-s-2}\,du$ converge locally uniformly on $\mc{U} = \{\Re s > 1 - c\}$ to $I(s)$. Hence
$\widetilde{D}_f(s) \defeq s(s+1)I(s) - (s+1)f(0)$ is analytic on $\mc{U}$ and agrees with $D_f(s)$ on $\Re s > 1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:converse}]
\textbf{Part \ref{thm:converse:a}.}
Fix a Dirichlet character $\chi$ modulo $q$, and put $f(m) = \chi(m)\lio(m)$ for $m \ge 0$. Grouping $x \in [M]$ and
$y \in [Y]$ by residue classes $r, r' \in \{0,\dots,q-1\}$ modulo $q$ and using periodicity $\chi(x+y) = \chi(r+r')$,
$\AP(q,c,C_0)$ implies $\abs{T_f(M,Y)} \le q^2 C_0 (M+1)^{2-c}$ for all $M \ge 1$ and $Y \in \{M,M+1\}$. By
\cref{lem:converse-mellin} ($B_0 = q^2 C_0$), $D_f(s) = \sum_{m \ge 1} \chi(m)\lio(m) m^{-s}$ continues analytically to
an analytic function $\widetilde{D}_f$ on $\mc{U} = \{\Re s > 1 - c\}$.

For $\Re s > 1$, complete multiplicativity of $\chi\lio$ and $(1 - \chi(p)p^{-s})(1 + \chi(p)p^{-s}) = 1 - \chi(p)^2 p^{-2s}$
give the Euler-product identity
\begin{equation}\label{eq:converse-euler}
  D_f(s)\,L(s,\chi) = L(2s,\chi^2) \qquad (\Re s > 1).
\end{equation}
Since $0 < c \le 1/2$, we have $\mc{U} \subseteq \{\Re s > 1/2\}$, where $Z(s) \defeq L(2s,\chi^2)$ is given by its
absolutely convergent Euler product and is therefore analytic and zero-free. By \cref{lem:continuation}, $L(s,\chi)$ is
analytic on $\mc{U}$ (if $\chi$ is non-principal) or analytic on $\mc{U}\setminus\{1\}$ with a simple pole at $s = 1$
(if $\chi$ is principal). By the identity theorem, $\widetilde{D}_f(s) L(s,\chi) = Z(s)$ holds on $\mc{U}$ (respectively
$\mc{U}\setminus\{1\}$). Since $Z(s)$ never vanishes on $\mc{U}$ (and a pole at $s = 1$ is not a zero), $L(s,\chi)$ has
no zero in $\mc{U}$.

\medskip\noindent\textbf{Part \ref{thm:converse:b}.}
Fix $q \ge 1$, $a, b \in \Z$, $M \ge 1$, and $Y \in \{M,M+1\}$. Let $n \ge n_0$ be minimal with $2^n \ge M + 1$, and set
$N = 2^n$. The progression slices $A \subseteq [M]$ and $B \subseteq [Y]$ lie in $[N]$, so
$\abs{\sum_{A\times B}\lio(x+y)} \le N^2 \disc(\Hank_N) \le N^{2-c}$. If $n > n_0$, minimality gives $N < 2(M+1)$, so
$N^{2-c} \le 4(M+1)^{2-c} \le 4^{n_0}(M+1)^{2-c}$; if $n = n_0$, $N^{2-c} \le 4^{n_0} \le 4^{n_0}(M+1)^{2-c}$. Thus
$\AP(q,c,4^{n_0})$ holds for every $q \ge 1$, and \ref{thm:converse:a} gives $\ZF(1-c)$.

\medskip\noindent\textbf{Part \ref{thm:converse:c}.}
This is \ref{thm:converse:a} at $q = 1$, where congruence conditions modulo $1$ are vacuous and $L(s,1) = \zeta(s)$.

\medskip\noindent\textbf{Part \ref{thm:converse:d}.}
Suppose $\AP(1,c,C_0)$ held for some $1/2 < c < 1$ and $C_0 \ge 1$. Applying \cref{lem:converse-mellin} to $f = \lio$
would continue $D_\lio(s) = \sum_{m\ge1}\lio(m)m^{-s}$ analytically to $\mc{U} = \{\Re s > 1 - c\}$, which contains
$s = 1/2$. By \eqref{eq:converse-euler} and \cref{lem:continuation}, $\widetilde{D}_\lio(s)\zeta(s) = \zeta(2s)$ on
$\mc{U}\setminus\{1/2, 1\}$. As $s \to 1/2$, the left-hand side approaches the finite limit
$\widetilde{D}_\lio(1/2)\zeta(1/2)$ while $\abs{\zeta(2s)} \to \infty$, a contradiction. Thus $\AP(1,c,C_0)$ fails for
every $C_0 \ge 1$, which is equivalent to the stated divergence of the supremum (via $c = 1/2 + \min(\delta, 1/4)$ in
one direction and $\delta = c - 1/2$ in the other).
\end{proof}

\begin{remark}[Sharpness and scale coverage]\label{rem:converse-tight}
Three features of \cref{thm:converse} are worth noting. First, \cref{thm:ap} shows that the exponent $1 - c$ in
\ref{thm:converse:a} is sharp on arithmetic rectangles. Second, the cap $c \le 1/2$ in \ref{thm:converse:b} matches the
universal matrix floor (\cref{prop:floor}), which forbids $\disc(\Hank_N) \le N^{-c}$ for $c > 1/2$ and large $N$.
Third, the doubling induction of \cref{lem:converse-mellin} uses bounds at all dyadic scales $n \ge n_0$; whether sparse
scale assumptions still exclude zeros remains open.
\end{remark}

% --- END sections/6_converse.tex ---
% --- BEGIN sections/7_exact.tex ---
\section{The discrepancy rate, exact formula, and M\"obius/character extensions}
\label{sec:exact}

We now assemble the forward and converse directions to characterize the discrepancy rate $\ell = \liminf_{n\to\infty} d_n$
of \LS{} (\cref{thm:main}) and prove the exact arithmetic-rectangle formula (\cref{thm:ap}). On general combinatorial
rectangles, $\ell$ is sandwiched between $1 - \bh(\Thstar)$ and $1 - \Thstar$ (\cref{fig:rate-diagram}); in particular,
$\ell > 0$ if and only if $\Thstar < 1$. On arithmetic rectangles (\cref{def:ap}), the gap disappears completely:
$\Thstar = 1 + \limsup_{N\to\infty} (\log \discAP(N))/\log N$. Finally, in \cref{sec:mobius-twist} we show that both the
sandwich and the exact arithmetic-rectangle formula carry over verbatim to the M\"obius matrix $[\mu(x+y)]$ (together
with conditional $\Omega(n)$ randomized communication bounds for \MS{}) and to character twists $[\chi_0(x+y)\lio(x+y)]$.

\begin{theorem}[The discrepancy rate of \LS{}]\label{thm:main}
Let $d_n$ be as in \eqref{eq:dn}, $\ell = \liminf_{n\to\infty} d_n$, $u = \limsup_{n\to\infty} d_n$, $\Thstar$ as in
\cref{def:zf}, and $\bh(\Theta)$ be the Baker--Harman--Zhang exponent \eqref{eq:bh}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:main:a} $1 - \bh(\Thstar) \le \ell \le 1 - \Thstar \ (\le 1/2)$, and $u \le 1/2$.
\item\label{thm:main:b} $\ell > 0$ if and only if $\Thstar < 1$: \LS{} has exponentially small uniform discrepancy at
  all large input lengths if and only if all Dirichlet $L$-functions share a zero-free half-plane $\Re s > \Theta$ with
  $\Theta < 1$.
\item\label{thm:main:c} Under GRH ($\Thstar = 1/2$), $1/4 \le \ell \le u \le 1/2$; conversely, $\ell = 1/2$ implies GRH.
\item\label{thm:main:d} If $\Thstar \ge 3/5$, then $(1 - \Thstar)/2 \le \ell \le 1 - \Thstar$; if
  $1/2 \le \Thstar < 4/7$, then $(7\Thstar{}^{2} - 10\Thstar + 4)/(4 - 2\Thstar) \le \ell \le 1 - \Thstar$.
\item\label{thm:main:e} \textup{(Exact formula on arithmetic rectangles.)}
  \[
    \Thstar = 1 + \limsup_{N\to\infty} \frac{\log \discAP(N)}{\log N} .
  \]
  In particular, GRH holds if and only if for every $\eps > 0$ there is $C(\eps)$ such that
  $\discAP(N) \le C(\eps) N^{-1/2+\eps}$ for all $N \ge 1$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, scale=1.0]
  % Coordinate mapping: X(Theta) = 16*(Theta - 0.5) in [0, 8], Y(r) = 10*r in [0, 5]
  % Shaded feasible sandwich region for \ell
  \fill[ShadeBlue]
    (0, 5.0) -- (8.0, 0.0) -- (1.6, 2.0) -- (1.1429, 2.0)
    -- (0.8, 2.1293) -- (0.4, 2.3030) -- (0, 2.5) -- cycle;

  % Subtle guide lines from axes to breakpoints
  \draw[gray!45, densely dashed, thin] (0, 2.0) -- (1.6, 2.0);
  \draw[gray!45, densely dashed, thin] (0.8, 0) -- (0.8, 2.1293);
  \draw[gray!45, densely dashed, thin] (1.1429, 0) -- (1.1429, 2.0);
  \draw[gray!45, densely dashed, thin] (1.6, 0) -- (1.6, 2.0);

  % Square-root ceiling u <= 1/2
  \draw[black!55, dashed, semithick] (0, 5.0) -- (8.0, 5.0)
    node[midway, above=2pt, font=\scriptsize, text=black!70] {Universal square-root ceiling $u \le \tfrac12$ (\cref{prop:floor})};

  % Older Baker-Harman curve (dotted) on [1/2, 4/7]
  \draw[black!55, densely dotted, thick] (0, 2.5) -- (0.8, 2.0) -- (1.1429, 2.0);

  % Lower curve: Baker-Harman-Zhang 1 - b(Theta^*)
  \draw[LinkColor!90!black, very thick]
    (0, 2.5) .. controls (0.38, 2.31) and (0.76, 2.14) .. (1.1429, 2.0)
    -- (1.6, 2.0) --
    node[pos=0.43, below=2.5pt, sloped, font=\scriptsize, text=LinkColor!90!black]
    {$1 - \bh(\Thstar)$ \ (Baker--Harman--Zhang)} (8.0, 0.0);

  % Upper curve: 1 - Theta^* (exact AP rate) with label cleanly above the line
  \draw[CiteColor!90!black, very thick] (0, 5.0) --
    node[pos=0.50, above=3pt, sloped, font=\scriptsize, text=CiteColor!90!black]
    {$1 - \Thstar$ \ (converse \& exact $\discAP$ rate)} (8.0, 0.0);

  % Axes
  \draw[->, semithick] (0,0) -- (8.55,0) node[right, font=\small] {$\Thstar$};
  \draw[->, semithick] (0,0) -- (0,5.55) node[above, font=\small] {Discrepancy rate};

  % X-axis ticks
  \foreach \x/\lbl in {0/{\tfrac12}, 0.8/{\tfrac{11}{20}}, 1.1429/{\tfrac47}, 1.6/{\tfrac35}, 8.0/{1}} {
    \draw[semithick] (\x, 0.07) -- (\x, -0.07) node[below, font=\scriptsize] {$\lbl$};
  }

  % Y-axis ticks
  \foreach \y/\lbl in {0/{0}, 2.0/{\tfrac15}, 2.5/{\tfrac14}, 5.0/{\tfrac12}} {
    \draw[semithick] (0.07, \y) -- (-0.07, \y) node[left, font=\scriptsize] {$\lbl$};
  }

  % Key points
  \fill[CiteColor!90!black] (0, 5.0) circle (2.2pt);
  \fill[LinkColor!90!black] (0, 2.5) circle (2.2pt);
  \fill[LinkColor!90!black] (1.1429, 2.0) circle (1.8pt);
  \fill[LinkColor!90!black] (1.6, 2.0) circle (1.8pt);
  \fill[black!80] (8.0, 0.0) circle (2.2pt);

  % Clean non-overlapping labels
  \node[font=\scriptsize, text=black!80] at (1.75, 2.68)
    {Feasible region for $\ell$};
  \draw[<-, thin, black!60] (0.52, 2.16) -- (0.52, 0.72);
  \node[anchor=north west, inner sep=0pt, font=\scriptsize, text=black!70] at (0.25, 0.66)
    {dotted: Baker--Harman};
\end{tikzpicture}
\caption{Admissible region (shaded) for the uniform discrepancy rate $\ell = \liminf_{n\to\infty} d_n$ as a function of
the optimal zero-free abscissa $\Thstar \in [1/2, 1]$ (\cref{thm:main}). On arithmetic rectangles, the rate equals the
upper boundary $1 - \Thstar$ with no gap (\cref{thm:ap}).}
\label{fig:rate-diagram}
\end{figure}

\subsection{Arithmetic rectangles}\label{sec:exact-ap}

\begin{theorem}[Arithmetic rectangles]\label{thm:ap}
Write $S(A,B) \defeq \sum_{x\in A,\,y\in B} \lio(x+y)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:ap:a} Let $1/2 \le \Theta < 1$ and assume $\ZF(\Theta)$. For every $\eps > 0$ there is
  $C = C(\eps,\Theta)$ such that for every $N \ge 1$ and every arithmetic rectangle $A \times B$ in $[N]^2$ (of any
  modulus $q \ge 1$), $\abs{S(A,B)} \le C N^{1+\Theta+\eps}$, that is, $\discAP(N) \le C N^{\Theta - 1 + \eps}$.
\item\label{thm:ap:b} Conversely, let $1/2 \le \Theta < 1$ and suppose that for every $\eps > 0$ and every $q \ge 1$
  there is $C(q,\eps)$ such that $\abs{S(A,B)} \le C(q,\eps) N^{1+\Theta+\eps}$ for all $N \ge 1$ and all arithmetic
  rectangles $A \times B$ of modulus $q$ in $[N]^2$. Then $\ZF(\Theta)$ holds.
\item\label{thm:ap:c} $\displaystyle \Thstar = 1 + \limsup_{N\to\infty} \frac{\log\discAP(N)}{\log N}$, and
  unconditionally $\limsup_{N\to\infty} (\log\discAP(N))/\log N \ge -1/2$.
\end{enumerate}
\end{theorem}

We use the orthogonality relations for Dirichlet characters modulo $q_1$ \citep[Section~4.2]{MontgomeryVaughan2007}:
for $\gcd(r_1,q_1) = 1$, $\frac{1}{\varphi(q_1)} \sum_{\psi \bmod q_1} \overline{\psi(r_1)}\,\psi(n) = \ind_{n \equiv r_1\ (q_1)}$.

\begin{lemma}[Ces\`aro kernel]\label{lem:exact-kernel}
For $y > 0$ and $c > 0$, $\frac{1}{2\pi i}\int_{(c)} \frac{y^s}{s(s+1)}\,ds = (1 - 1/y)_+$, with absolute convergence.
\end{lemma}

\begin{proof}
Absolute convergence holds since $\abs{y^s} = y^c$ and $\abs{s(s+1)} \ge \max(c^2, t^2)$ on $\Re s = c$. If $y \le 1$,
shifting the contour right to $\Re s = A \to +\infty$ crosses no poles and is bounded by $y^A \pi/A \to 0$. If $y > 1$,
shifting left to $\Re s = -(n + 1/2)$ ($n \to \infty$) picks up the simple poles at $s = 0$ (residue $1$) and $s = -1$
(residue $-1/y$), while the left vertical integral is bounded by $y^{-(n+1/2)} \pi/(n-1/2) \to 0$.
\end{proof}

\begin{lemma}[Uniform Riesz bounds under $\ZF(\Theta)$]\label{lem:exact-riesz}
Let $1/2 \le \Theta < 1$ and assume $\ZF(\Theta)$. For $0 < \eps \le 1/2$ there is $K_2 = K_2(\eps,\Theta)$ such that for
every $q_1 \ge 1$, every Dirichlet character $\psi$ modulo $q_1$, and every $V > 0$, both
$R^*_\psi(V) \defeq \sum_{m \ge 1} (V-m)_+ \psi(m)\lio(m)$ and
$R^{*,\mu}_\psi(V) \defeq \sum_{m \ge 1} (V-m)_+ \psi(m)\mu(m)$ satisfy
\begin{equation}\label{eq:exact-riesz}
  \abs{R^*_\psi(V)} \le K_2\, q_1^{\eps} V^{1+\Theta+\eps},
  \qquad
  \abs{R^{*,\mu}_\psi(V)} \le K_2\, q_1^{\eps} V^{1+\Theta+\eps}.
\end{equation}
\end{lemma}

\begin{proof}
Both sums vanish for $V \le 1$, so assume $V > 1$. Applying \cref{lem:exact-kernel} with $y = V/m$ and $c = 2$ and
summing over $m \ge 1$ by Fubini's theorem gives
\[
  R^*_\psi(V) = \frac{1}{2\pi i}\int_{(2)} D_\psi(s)\,\frac{V^{s+1}}{s(s+1)}\,ds,
  \qquad
  R^{*,\mu}_\psi(V) = \frac{1}{2\pi i}\int_{(2)} M_\psi(s)\,\frac{V^{s+1}}{s(s+1)}\,ds,
\]
where for $\Re s > 1$, Euler products give $D_\psi(s) = L(2s,\psi^2)/L(s,\psi)$ and $M_\psi(s) = 1/L(s,\psi)$.
By \cref{lem:continuation} and $\ZF(\Theta)$, $1/L(s,\psi)$ extends analytically to $h_\psi(s)$ on $\Re s > \Theta$
(with $h_\psi(1) = 0$ when $\psi$ is principal), while $L(2s,\psi^2)$ is analytic on $\Re s > 1/2$ with
$\abs{L(2s,\psi^2)} \le \zeta(2\sigma)$. By \cref{prop:zerofree-growth}, $\abs{h_\psi(s)} \le C_{\mathrm{X}}(\eps,\Theta)
(q_1(\abs{t}+2))^{\eps}$ for $\sigma \ge s_1 \defeq \Theta + \eps$.

Shifting the line of integration from $\Re s = 2$ to $\Re s = s_1$ crosses no poles; the horizontal segments at height
$\pm T$ decay as $O(T^{\eps - 2}) \to 0$ since $\eps \le 1/2 < 1$. On $\Re s = s_1$, $\abs{L(2s,\psi^2)} \le
\zeta(1+2\eps)$ (and $\zeta(1+2\eps) > 1$ also majorizes the factor $1$ in $M_\psi$), while
$\abs{s(s+1)} \ge (1/2 + t^2)/2$. Thus \eqref{eq:exact-riesz} holds with
$K_2(\eps,\Theta) = \frac{1}{\pi}\zeta(1+2\eps) C_{\mathrm{X}}(\eps,\Theta) \int_{\R} (\abs{t}+2)^{\eps}(1/2+t^2)^{-1}dt$.
\end{proof}

\begin{proof}[Proof of \cref{thm:ap}]
\textbf{Part \ref{thm:ap:a}.}
It suffices to treat $0 < \eps \le 1/2$. Let $A \times B$ be an arithmetic rectangle of modulus $q$ in $[N]^2$ with
least nonnegative residues $0 \le a_0, b_0 \le q-1$. If $q > N$, then $\abs{A}, \abs{B} \le 1$ and $\abs{S(A,B)} \le 1
\le N^{1+\Theta+\eps}$; assume $1 \le q \le N$ and $M \defeq \abs{A} \ge 1$, $M' \defeq \abs{B} \ge 1$, noting
$M, M' \le \ceil{N/q} \le 2N/q$. With $r = a_0 + b_0 \in [0, 2q-2]$ and $G(u) \defeq \sum_{m\ge0}(u-m)_+\lio(r+qm)$,
Step 1 of \cref{lem:converse-mellin} gives
\begin{equation}\label{eq:exact-three}
  S(A,B) = \sum_{x_1\in[M],\,y_1\in[M']} \lio(r + q(x_1+y_1)) = G(M+M'-1) - G(M-1) - G(M'-1).
\end{equation}
For each integer $u \in [0, M+M'-1]$ (so $u < 4N/q$ and $U \defeq r + qu \le 6N$), substituting $k = r + qm$ writes
$G(u) = \frac{1}{q}[W(U) - E(u)]$, where $W(U) = \sum_{k\ge0, k\equiv r\ (q)} (U-k)_+ \lio(k)$ and
$\abs{E(u)} = \ind_{r\ge q}\, q(u+1) \le q(u+1)$. Separating $k = 0$ leaves
$W^*(U) = \sum_{k\ge1, k\equiv r\ (q)} (U-k)_+ \lio(k)$. Put $g = \gcd(r,q)$, $q_1 = q/g$, $r_1 = r/g$ ($\gcd(r_1,q_1)=1$),
and $V = U/g$. Writing $k = g k_1$, complete multiplicativity $\lio(g k_1) = \lio(g)\lio(k_1)$ and character
orthogonality modulo $q_1$ yield
\[
  W^*(U) = \frac{g\lio(g)}{\varphi(q_1)} \sum_{\psi \bmod q_1} \overline{\psi(r_1)}\, R^*_\psi(V).
\]
By \cref{lem:exact-riesz}, $\abs{W^*(U)} \le g K_2 q_1^{\eps}(U/g)^{1+\Theta+\eps} \le K_2 q^{\eps} U^{1+\Theta+\eps}$.
Since $q^{\eps - 1} \le 1$ and $U \le 6N$, we get $\abs{G(u)} \le (11 + 216 K_2) N^{1+\Theta+\eps}$ and hence
$\abs{S(A,B)} \le 3(11 + 216 K_2) N^{1+\Theta+\eps}$.

\medskip\noindent\textbf{Part \ref{thm:ap:b}.}
Suppose $L(\rho,\chi) = 0$ for some $\chi \bmod q$ with $\Re\rho > \Theta$. Pick $0 < \eps < \min(\Re\rho - \Theta,
1 - \Theta)$ and put $c = 1 - \Theta - \eps \in (0, 1/2]$. Applying the hypothesis at $N = M + 1$ yields
$\AP(q, c, \max(1, C(q,\eps)))$, so \cref{thm:converse}\ref{thm:converse:a} forbids zeros of $L(s,\chi)$ in
$\Re s > 1 - c = \Theta + \eps$, contradicting $\Re\rho > \Theta + \eps$.

\medskip\noindent\textbf{Part \ref{thm:ap:c}.}
Let $\beta = \limsup_{N\to\infty}(\log\discAP(N))/\log N \in [-2,0]$. By \cref{lem:zf}, $\ZF(\Thstar)$ holds, so
\ref{thm:ap:a} gives $\beta \le \Thstar - 1$. If $\beta < -1/2$, choosing $1/2 < c < \min(1, -\beta)$ would imply
$\AP(1, c, C_0)$ on $[M]\times[Y]$ ($q=1$), contradicting \cref{thm:converse}\ref{thm:converse:d}; hence $\beta \ge -1/2$.
Finally, if $\beta < \Thstar - 1$, picking $\Theta \in (1+\beta, \Thstar) \subseteq (1/2, 1)$ gives
$\discAP(N) \ll N^{\Theta - 1}$, whence $\ZF(\Theta)$ holds by \ref{thm:ap:b}, contradicting minimality of $\Thstar$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:floor} (\eqref{eq:hankel-dn-floor}), $u \le 1/2$. If $\Thstar < 1$, \cref{thm:expsum}\ref{thm:expsum:b}
at $\Theta = \Thstar$ (\cref{lem:zf}) gives $\ell \ge 1 - \bh(\Thstar)$, while for $\Thstar = 1$ this reads $\ell \ge 0$.
Conversely, for any $0 < c < \ell \le 1/2$, we have $\disc(\Hank_{2^n}) \le 2^{-cn}$ for all large $n$, so
\cref{thm:converse}\ref{thm:converse:b} gives $\ZF(1-c)$ and hence $\Thstar \le 1 - c$; letting $c \uparrow \ell$ yields
$\ell \le 1 - \Thstar$, proving \ref{thm:main:a}. Parts \ref{thm:main:b}--\ref{thm:main:d} read off \ref{thm:main:a} and
\eqref{eq:bh}, and \ref{thm:main:e} is \cref{thm:ap}\ref{thm:ap:c}.
\end{proof}

\subsection{Extensions to the M\"obius function and character twists}\label{sec:mobius-twist}

Although the M\"obius matrix $M_N^{\mu} = [\mu(x+y)]_{x,y \in [N]}$ ($\mu(0) = 0$) and character-twisted Liouville
matrices $\Hank_N^{(\chi_0)} = [\chi_0(x+y)\lio(x+y)]_{x,y \in [N]}$ ($\chi_0 \bmod q_0$, with $\chi_0(0) = 0$ for
$q_0 > 1$) contain zero entries and are not sign matrices, our generalized square-root floor (\cref{prop:floor}) and
Mellin lemma (\cref{lem:converse-mellin}) allow us to extend \cref{thm:main,thm:ap,thm:cc} to both families.

\begin{theorem}[M\"obius-Sum and character twists]\label{thm:mobius-twist}
Write $\disc(M_{2^n}^{\mu}) = 2^{-n d_n(\mu)}$, $\ell(\mu) = \liminf_n d_n(\mu)$, $u(\mu) = \limsup_n d_n(\mu)$, and
likewise $d_n(\chi_0\lio)$, $\ell(\chi_0\lio)$, $u(\chi_0\lio)$ for a fixed Dirichlet character $\chi_0$ modulo $q_0 \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{thm:mt:a} \textup{(Discrepancy rates and exact AP formulas.)} Both $M_N^{\mu}$ and $\Hank_N^{(\chi_0)}$
  satisfy
  \[
    1 - \bh(\Thstar) \le \ell(\mu) \le 1 - \Thstar, \quad u(\mu) \le \tfrac12, \qquad
    1 - \bh(\Thstar) \le \ell(\chi_0\lio) \le 1 - \Thstar, \quad u(\chi_0\lio) \le \tfrac12,
  \]
  and the exact arithmetic-rectangle identities
  \[
    \Thstar = 1 + \limsup_{N\to\infty} \frac{\log \discAP(M_N^{\mu})}{\log N}
            = 1 + \limsup_{N\to\infty} \frac{\log \discAP(\Hank_N^{(\chi_0)})}{\log N} .
  \]
\item\label{thm:mt:b} \textup{(Communication complexity of \MS{}.)} For the task $M_n^{\mu}(x,y) = \mu(x+y) \in
  \{-1,0,+1\}$ on $[2^n] \times [2^n]$: if $1/2 \le \Theta < 1$ and $\ZF(\Theta)$ holds ($\kappa = 1 - \bh(\Theta)$),
  then for every $\eps > 0$ there is $C = C(\eps,\Theta) \ge 1$ such that for all $n \ge 1$ and $0 \le \delta < 1/2$,
  \[
    \Rpub_\delta(M_n^{\mu}) \ge (2\kappa - \eps) n - 2\log_2\bigl(C/(1 - 2\delta)\bigr) ;
  \]
  unconditionally, for every $a > 0$ there is $K_a \ge 1$ with $\Rpub_\delta(M_n^{\mu}) \ge a\log_2 n -
  2\log_2(K_a/(1-2\delta))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Floors via Frobenius density).}
Using $\mu(m)^2 = \sum_{d^2 \mid m} \mu(d)$ for $m \ge 1$, the number of squarefree integers in $[1, X]$ is
$\sum_{d \le \sqrt{X}} \mu(d)\floor{X/d^2} = \frac{6}{\pi^2} X + O(\sqrt{X})$. Summing over rows $x \in [N]$ gives
$\norm{M_N^{\mu}}_F^2 = \frac{6}{\pi^2} N^2 + O(N^{3/2})$. Similarly, $\abs{\chi_0(m)\lio(m)}^2 = \ind_{\gcd(m,q_0)=1}$
gives $\norm{\Hank_N^{(\chi_0)}}_F^2 = \frac{\varphi(q_0)}{q_0} N^2 + O(q_0 N)$. Applying \cref{prop:floor} yields
$\disc(M_N^{\mu}) = \Omega(N^{-1/2})$ and $\disc(\Hank_N^{(\chi_0)}) = \Omega_{q_0}(N^{-1/2})$, so $u(\mu) \le 1/2$ and
$u(\chi_0\lio) \le 1/2$.

\medskip\noindent\textbf{Step 2 (Forward bounds and \ref{thm:mt:b}).}
Define $S_N(\mu) \defeq \sup_\alpha \abs{\sum_{m=1}^{2N-2} \mu(m)\e(m\alpha)}$; \cref{thm:BH,thm:Dav} bound $S_N(\mu)$
directly, so \cref{thm:hankel}\ref{thm:hankel:c} gives $\ell(\mu) \ge 1 - \bh(\Thstar)$. For $\chi_0\lio$, expanding
$\chi_0(m) = \sum_{a=0}^{q_0-1} \widehat{\chi_0}(a)\e(am/q_0)$ on $\Z/q_0\Z$ with $\sum_a \abs{\widehat{\chi_0}(a)} \le
\sqrt{q_0}$ (by Cauchy--Schwarz and Parseval) gives $S_N(\chi_0\lio) \le \sqrt{q_0}\, S_N + 1$, whence
$\ell(\chi_0\lio) \ge 1 - \bh(\Thstar)$.

For \ref{thm:mt:b}, take a public-coin protocol of cost $c$ for $M_n^{\mu}$ with error at most $\delta$ (mapping outputs
outside $\{-1,0,+1\}$ to $0$). Whenever $\mu(x+y) \in \{-1,+1\}$, $\mu(x+y)\pi(x,y)$ equals $+1$ if $\pi(x,y)=\mu(x+y)$
and is $\ge -1$ otherwise, while $\mu(x+y)\pi(x,y) = 0$ when $\mu(x+y) = 0$. Thus
$\E_\pi[\sum_{x,y\in[N]} \mu(x+y)\pi(x,y)] \ge (1 - 2\delta)\norm{M_N^{\mu}}_F^2 \ge c_0(1-2\delta)N^2$ for an absolute
constant $c_0 > 0$ ($N = 2^n \ge 2$). Partitioning into $m \le 2^c$ rectangles with outputs $l_j \in \{-1,0,+1\}$
($\abs{l_j} \le 1$) and applying \cref{thm:hankel}\ref{thm:hankel:b} and Cauchy--Schwarz gives
$c_0(1-2\delta)N^2 \le 2^{c/2} N\, S_N(\mu)$, from which \ref{thm:mt:b} follows via \cref{thm:BH,thm:Dav}.

\medskip\noindent\textbf{Step 3 (Converses and exact AP formulas).}
\emph{For $M_N^{\mu}$:} If every modulus-$q$ arithmetic rectangle in $[N]^2$ has $\mu$-sum $\le C(q,\eps) N^{2-c}$ for
some $0 < c < 1$, twisting by $\chi \bmod q$ and applying \cref{lem:converse-mellin} to $f = \chi\mu$ continues
$D_f(s) = 1/L(s,\chi)$ analytically to $\Re s > 1 - c$; since $D_f(s) L(s,\chi) = 1$, $L(s,\chi)$ has no zeros in
$\Re s > 1 - c$. Note that $\zeta(s)$ has nontrivial zeros on $\Re s = 1/2$ \citep[Theorem~2.12]{Titchmarsh1986}, which
forces $c \le 1/2$ for $q = 1$ and hence $\limsup_N (\log\discAP(M_N^{\mu}))/\log N \ge -1/2$, while yielding
$\ell(\mu) \le 1 - \Thstar$ and $\limsup_N (\log\discAP(M_N^{\mu}))/\log N \ge \Thstar - 1$. Conversely, under
$\ZF(\Theta)$, repeat the proof of \cref{thm:ap}\ref{thm:ap:a} with $\mu$ in place of $\lio$: at $g = \gcd(r,q)$,
$q = g q_1$, either $\mu(g) = 0$ (so $W^*(U) = 0$) or $\mu(g k_1) = \mu(g)\chi_{0,g}(k_1)\mu(k_1)$, where $\chi_{0,g}$ is
the principal character modulo $g$. For each $\psi \bmod q_1$, $\widetilde{\psi} = \psi\chi_{0,g}$ is a character modulo
$q$, so \cref{lem:exact-riesz} bounds $\abs{R^{*,\mu}_{\widetilde{\psi}}(V)} \le K_2 q^{\eps} V^{1+\Theta+\eps}$, giving
$\discAP(M_N^{\mu}) \ll_{\eps,\Theta} N^{\Theta - 1 + \eps}$.

\emph{For $\Hank_N^{(\chi_0)}$:} Given any modulus $q \ge 1$ and character $\xi \bmod q$, set $Q = \mathrm{lcm}(q_0, q)$
and let $\psi \bmod Q$ be $\xi\overline{\chi_0} \chi_{0,Q}$. Then $(\psi\chi_0)(m) = \xi(m)\chi_{0,Q}(m)$ has
$L(s,\psi\chi_0) = L(s,\xi)\prod_{p \mid Q, p \nmid q}(1 - \xi(p)p^{-s})$, which has the exact same zeros as $L(s,\xi)$ in
$\Re s > 0$ (and for $q = 1, \xi = 1$, $L(2s,\chi_{0,q_0})/L(s,\chi_{0,q_0})$ still has a pole at $s = 1/2$, giving the
unconditional $-1/2$ barrier). Applying \cref{lem:converse-mellin} to $f = \psi\chi_0\lio$ at modulus $Q$ therefore
proves $\ell(\chi_0\lio) \le 1 - \Thstar$ and $\limsup_N (\log\discAP(\Hank_N^{(\chi_0)}))/\log N \ge \Thstar - 1$.
Conversely, under $\ZF(\Theta)$, partitioning any modulus-$q$ arithmetic rectangle $A \times B$ into at most $q_0^2$
arithmetic sub-rectangles $A_u \times B_v$ of modulus $Q = \mathrm{lcm}(q_0, q)$ makes $\chi_0(x+y)$ constant on each
$A_u \times B_v$, so \cref{thm:ap}\ref{thm:ap:a} directly bounds $\abs{\sum_{A\times B}\chi_0(x+y)\lio(x+y)} \le q_0^2
C(\eps,\Theta) N^{1+\Theta+\eps}$.
\end{proof}

% --- END sections/7_exact.tex ---
% --- BEGIN sections/8_primes.tex ---
\section{An unconditional companion: is \texorpdfstring{$x+y$}{x+y} prime?}
\label{sec:primes}

In sharp contrast to \LS{}---where uniform discrepancy bounds are equivalent to zero-free strips---the companion
problem \PS{},
\[
  P_n : [N]\times[N]\to\{0,1\}, \qquad P_n(x,y) = \ind_{x+y \text{ prime}} \qquad (N = 2^n),
\]
admits strong unconditional communication lower bounds via Montgomery's large sieve (\cref{thm:largesieve}).

The large sieve enters in two complementary ways, depending on whether errors are permitted:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Zero-error and nondeterministic certificates:} If $A \times B \subseteq [N/2, N)^2$ is $1$-monochromatic
  ($x + y$ is prime for all $(x,y) \in A \times B$), then $x + y \ge N > N^{1/2}$ avoids divisibility by \emph{every}
  prime $p \le N^{1/2}$. Weighting the residue-class discrepancy at modulus $p$ by $p$ across all primes $p \le N^{1/2}$
  caps the area $\abs{A}\abs{B}$ at $O(N \log^2 N)$ (\cref{thm:primes}\ref{thm:primes:e}), pinning down both the
  $1$-nondeterministic complexity $\None(P_n)$ and the deterministic complexity $\Dcc(P_n)$ to $n - O(\log n)$
  (\cref{thm:primes}\ref{thm:primes:f}).
\item \emph{Bounded-error randomized protocols:} When errors are allowed, a single prime divisor $p$ no longer forbids a
  pair, so we restrict to medium primes $p \in (N^{1/4}, N^{1/2}]$, of which at most four can divide any nonzero sum
  $x + y < 2N$. The large sieve shows that every rectangle of area at least $64 N^{3/2}$ contains at least a $1/20$
  fraction of composite sums (\cref{thm:primes}\ref{thm:primes:a}). Because prime sums have density $\Theta(1/n)$ in
  $[N]^2$, a constant-error protocol must first be amplified to error $\Theta(1/n)$ at the cost of $O(\log n)$
  repetitions, yielding $\Rpub_{1/3}(P_n) \ge n/(40\log n)$ for all large $n$ (\cref{thm:primes}\ref{thm:primes:c}).
\end{enumerate}

\begin{theorem}[Unconditional complexity of \PS{}]\label{thm:primes}
There exist absolute constants $n_1 \le n_2 \le n_3$ and $n_4$ such that for $N = 2^n$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item\label{thm:primes:a} \textup{(Corruption of large rectangles.)} For $n \ge n_1$ and all $A, B \subseteq [N]$ with
    $\abs{A}\abs{B} \ge 64 N^{3/2}$,
    \[
      \#\set{(x,y)\in A\times B : x+y \text{ is not prime}} \;\ge\; \frac{\abs{A}\abs{B}}{20}.
    \]
  \item\label{thm:primes:b} \textup{(Distributional threshold.)} For $n \ge n_2$, any deterministic protocol of cost $c$
    computing $g : [N]^2 \to \{0,1\}$ with $\#\set{(x,y)\in[N]^2 : g(x,y)\ne P_n(x,y)} \le N^2/(210n)$ satisfies
    $c \ge n/2 - \log_2 n - 10$.
  \item\label{thm:primes:c} \textup{(Randomized lower bound.)} For $n \ge n_2$,
    \[
      \Rpub_{1/3}(P_n) \;\ge\; \frac{n/2 - \log_2 n - 10}{18\log(210n) + 1},
    \]
    and in particular $\Rpub_{1/3}(P_n) \ge n/(40\log n)$ for all $n \ge n_3$.
  \item\label{thm:primes:d} \textup{(Upper bounds.)} $\Dcc(P_n) \le n + 1$ for all $n \ge 1$, while for $n \ge n_2$ the
    zero-communication protocol outputting $0$ errs on at most a $3/n$ fraction of $[N]^2$.
  \item\label{thm:primes:e} \textup{(Area of $1$-monochromatic rectangles, valid for all $n \ge 2$.)} For every $n \ge 2$
    and all subsets $A, B \subseteq \{N/2, \dots, N-1\}$ such that $x + y$ is prime for every $(x,y) \in A \times B$,
    \[
      \abs{A}\abs{B} \;\le\; \frac{9 N^2}{4\,\pi(N^{1/2})^2} .
    \]
  \item\label{thm:primes:f} \textup{(Nondeterministic and deterministic complexity.)} For all $n \ge n_4$,
    \[
      n - 3\log_2 n - 2 \;\le\; \None(P_n) \;\le\; \Dcc(P_n) \;\le\; n + 1 .
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Residue-class variance and the large sieve).}
Fix subsets $A, B$ contained in an interval $\mc{I}$ of $L$ consecutive integers, and for a prime $p$ and residue
$h \bmod p$ put $A(p,h) = \#\set{x\in A : x \equiv h \pmod p}$, $\delta_A(p,h) = A(p,h) - \abs{A}/p$, and similarly
$B(p,h), \delta_B(p,h)$. Since $\sum_{h \bmod p} \delta_A(p,h) = \sum_{h \bmod p} \delta_B(p,h) = 0$ and $p \mid (x+y)$
if and only if $y \equiv -x \pmod p$, the count $T_p \defeq \#\set{(x,y)\in A\times B : p \mid (x+y)}$ satisfies
\begin{equation}\label{eq:primes-Tp}
  T_p - \frac{\abs{A}\abs{B}}{p} = \sum_{h \bmod p} \delta_A(p,h)\,\delta_B(p,-h),
  \qquad\text{so}\qquad
  \abs*{T_p - \frac{\abs{A}\abs{B}}{p}} \le a_p b_p
\end{equation}
by Cauchy--Schwarz, where $a_p = (\sum_h \delta_A(p,h)^2)^{1/2}$ and $b_p = (\sum_h \delta_B(p,h)^2)^{1/2}$. Applying
\cref{thm:largesieve} on $\mc{I}$ with $Q = N^{1/2}$ yields
\begin{equation}\label{eq:primes-ls}
  \sum_{p \le N^{1/2}} p\,a_p^2 \le (L + N)\abs{A},
  \qquad
  \sum_{p \le N^{1/2}} p\,b_p^2 \le (L + N)\abs{B}.
\end{equation}

\medskip\noindent\textbf{Step 2 (Proof of \ref{thm:primes:e} and \ref{thm:primes:f}).}
For \ref{thm:primes:e}, take $\mc{I} = \{N/2, \dots, N-1\}$, of length $L = N/2$, and assume $A \times B \subseteq \mc{I}^2$
is nonempty and $1$-monochromatic. Every $(x,y) \in A \times B$ has $x + y \ge N > N^{1/2}$ prime, so $T_p = 0$ for
every prime $p \le N^{1/2}$. Multiplying \eqref{eq:primes-Tp} by $p$ gives $\abs{A}\abs{B} \le (p^{1/2} a_p)(p^{1/2} b_p)$.
Summing over all $\pi(N^{1/2})$ primes $p \le N^{1/2}$ and applying Cauchy--Schwarz and \eqref{eq:primes-ls}
($L + N = \tfrac32 N$) gives
\[
  \pi(N^{1/2})\,\abs{A}\abs{B}
  \le \sum_{p \le N^{1/2}} \bigl(p^{1/2} a_p\bigr)\bigl(p^{1/2} b_p\bigr)
  \le \frac32 N \sqrt{\abs{A}\abs{B}},
\]
which rearranges to $\abs{A}\abs{B} \le 9 N^2 / (4\,\pi(N^{1/2})^2)$, proving \ref{thm:primes:e}.

For \ref{thm:primes:f}, assume $n \ge 3$ so $N/4 \in \Z$. Every prime $p \in (\tfrac54 N, \tfrac32 N]$ has at least
$N/4$ representations $x + y = p$ with $(x,y) \in \{N/2, \dots, N-1\}^2$ (namely $N/2 + 1 \le x \le \tfrac34 N + 1$).
By \cref{thm:pnt}, for all sufficiently large $n$ we have both $\pi(\tfrac32 N) - \pi(\tfrac54 N) \ge N/(3n)$ (since
$1/(4\log 2) \approx 0.361 > 1/3$) and $\pi(N^{1/2}) \ge 2.7\,N^{1/2}/n$ (since $2/\log 2 \approx 2.885 > 2.7$), so
$\{N/2, \dots, N-1\}^2$ contains at least $N^2/(12n)$ prime pairs while every $1$-monochromatic rectangle in it has area
at most $9 N^2 / (4 \cdot 7.29\,N/n^2) < \tfrac13 N n^2$ by \ref{thm:primes:e}. Intersecting any $1$-monochromatic cover
$R_1, \dots, R_m$ of $P_n^{-1}(1)$ with $\{N/2,\dots,N-1\}^2$ forces $m \ge (N^2/(12n))/(\tfrac13 N n^2) = N/(4n^3)$,
whence $\None(P_n) = \ceil{\log_2 C^1(P_n)} \ge n - 3\log_2 n - 2$.

\medskip\noindent\textbf{Step 3 (Proof of \ref{thm:primes:a}).}
Now take $\mc{I} = [N]$ ($L = N$, $L + N = 2N$) and let $\mc{P}_N$ be the set of primes in $(N^{1/4}, N^{1/2}]$. By
\cref{thm:mertens}, $\sum_{p \in \mc{P}_N} 1/p = \log 2 + O(1/\log N) \ge 0.6$ for all $n \ge n_1$ (taking $n_1 \ge 4$,
so $N \ge 16$). Since $1/p < N^{-1/4}$ on $\mc{P}_N$, Cauchy--Schwarz and \eqref{eq:primes-ls} give
$\sum_{p\in\mc{P}_N} a_p b_p \le N^{-1/4}\cdot 2N\sqrt{\abs{A}\abs{B}} = 2N^{3/4}\sqrt{\abs{A}\abs{B}}$. When
$\abs{A}\abs{B} \ge 64 N^{3/2}$, this error is at most $\abs{A}\abs{B}/4$, so \eqref{eq:primes-Tp} gives
$\sum_{p\in\mc{P}_N} T_p \ge (0.6 - 0.25)\abs{A}\abs{B} = 0.35\abs{A}\abs{B}$.

Each nonzero sum $x + y \in [1, 2N-2]$ is divisible by at most $4$ primes in $\mc{P}_N$ (since $(N^{1/4})^5 \ge 2N$ for
$N \ge 16$), while $(0,0)$ is counted at most $\abs{\mc{P}_N} \le N^{1/2}$ times. Thus at least
$(0.35\abs{A}\abs{B} - N^{1/2})/4$ pairs in $A \times B$ have a prime divisor in $\mc{P}_N$. At most
$N^{1/2}(N^{1/2}+1) \le 2N$ of those pairs satisfy $x + y = p \in \mc{P}_N$ (hence prime); all others are composite.
Since $3N \le 3\abs{A}\abs{B}/(64\cdot 4) < 0.012\abs{A}\abs{B}$, at least $(0.0875 - 0.012)\abs{A}\abs{B} >
\abs{A}\abs{B}/20$ pairs in $A \times B$ have $x + y$ not prime.

\medskip\noindent\textbf{Step 4 (Prime pair count and proof of \ref{thm:primes:b}--\ref{thm:primes:d}).}
Let $\Pi_N = \#\set{(x,y)\in[N]^2 : x+y \text{ prime}}$. Keeping primes in $(N/2, N-1]$ (each with $p + 1 > N/2$
representations) and bounding all $p \le 2N$ by $N$ representations each, \cref{thm:pnt} provides $n_2 \ge n_1$ such
that for all $n \ge n_2$,
\begin{equation}\label{eq:primes-count}
  \frac{N^2}{5n} \;\le\; \Pi_N \;\le\; \frac{3 N^2}{n}.
\end{equation}
This immediately proves \ref{thm:primes:d}. For \ref{thm:primes:b}, partition $[N]^2$ into at most $2^c$ monochromatic
rectangles (\cref{fact:rect}) and let $\mc{R}_1$ be the subcollection where $g = 1$. By \ref{thm:primes:a}, those
$R \in \mc{R}_1$ with $\abs{R} \ge 64 N^{3/2}$ have total area at most $20 E$, where $E \le N^2/(210n)$ is the total
number of errors of $g$, while those with $\abs{R} < 64 N^{3/2}$ have total area $< 64 \cdot 2^c N^{3/2}$. By
\eqref{eq:primes-count}, $N^2/(5n) \le \Pi_N \le E + 20 E + 64\cdot 2^c N^{3/2} \le N^2/(10n) + 64\cdot 2^c N^{3/2}$,
forcing $2^c \ge N^{1/2}/(640n)$ and $c \ge n/2 - \log_2 n - 10$.

Finally, for \ref{thm:primes:c}, repeating a $(1/3)$-error public-coin protocol of cost $c$ independently
$t = \ceil{18\log(210n)}$ times and taking strict majority yields a public-coin protocol of cost $tc$ whose worst-case
error is at most $\exp(-2(t/6)^2/t) = e^{-t/18} \le 1/(210n)$ by \cref{thm:hoeffding}. Fixing coins that achieve at most
the expected number of input errors gives a deterministic protocol of cost $tc$ with $\le N^2/(210n)$ errors, so
\ref{thm:primes:b} yields $tc \ge n/2 - \log_2 n - 10$, proving the first inequality of \ref{thm:primes:c}; since
$1/(2\cdot 18) = 1/36 > 1/40$, the asymptotic bound holds for $n \ge n_3$.
\end{proof}

\begin{remark}[Sharpness and barriers]\label{rem:primes-tightness}
Part \ref{thm:primes:f} determines $\None(P_n)$ and $\Dcc(P_n)$ up to an additive $O(\log n)$ term, and rank computations
suggest $\Dcc(P_n) = n + 1$ for every $n \ge 1$ (\cref{sec:discussion}). For randomized protocols, part
\ref{thm:primes:b} is sharp in its distributional error threshold $\Theta(1/n)$ by \ref{thm:primes:d}; eliminating the
$\log n$ amplification factor in \ref{thm:primes:c} would require a one-sided corruption bound against a balanced
distribution weighting prime sums and composite sums equally, which calls for an upper-bound sieve on sumsets $A + B$
of density $N^{-\delta}$ (\cref{prob:primes}).
\end{remark}

% --- END sections/8_primes.tex ---
% --- BEGIN sections/9_discussion.tex ---
\section{Small cases, numerical evidence, and open problems}\label{sec:discussion}

This section summarizes exact small-scale computations, numerical estimates of the Hankel symbol and spectral norm, and
the main open questions suggested by our results. None of the theorems in earlier sections relies on numerical
approximations.

\subsection{Exact computations at small scales}

\paragraph{Exact discrepancy and deterministic complexity of \LS{}.}
For $N \le 24$, exhaustive enumeration over subsets $A \subseteq [N]$ yields the exact maximum rectangle sum
$\max_{A,B} \abs{\sum_{A\times B}\lio(x+y)}$ of $\Hank_N$ (\cref{tab:exact}), alongside the universal floor
$N^{3/2}/(4\sqrt3)$ of \cref{prop:floor}. At $N = 2, 4, 8, 16$ we find $\disc(\Hank_N) = 1/2,\ 3/16,\ 3/16,\ 31/256$,
corresponding to $d_1 = 1$, $d_2 \approx 1.208$, $d_3 \approx 0.805$, and $d_4 \approx 0.761$. Exhaustive search over
protocol trees independently confirms $\Dcc(F_1) = 2$, $\Dcc(F_2) = 3$, and $\Dcc(F_3) = 4$, matching \cref{thm:det}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & Largest rectangle sum & $\disc(\Hank_N)$ & Floor $N^{3/2}/(4\sqrt3)$ \\
\midrule
$4$  & $3$  & $0.1875$ & $1.15$ \\
$8$  & $12$ & $0.1875$ & $3.27$ \\
$12$ & $22$ & $0.1528$ & $6.00$ \\
$16$ & $31$ & $0.1211$ & $9.24$ \\
$20$ & $50$ & $0.1250$ & $12.91$ \\
$24$ & $67$ & $0.1163$ & $16.97$ \\
\bottomrule
\end{tabular}
\caption{Exact largest rectangle sums of $\Hank_N$ (with convention $\lio(0) = 1$).}
\label{tab:exact}
\end{table}

\paragraph{Ranks of $\Hank_N$ and of the \PS{} Hankel matrix $P_N$.}
Computing the rational rank of $\Hank_N$ modulo three large primes for all $N \le 400$ and for $N \in \{512, 768, 1024\}$
shows that $\Hank_N$ is nonsingular in every tested case except $N = 3$ (where rows $0$ and $2$ are $(1,1,-1)$ and
$(-1,-1,1)$, giving rank $2$ and showing that the bound $N - 1$ of \cref{thm:rank}\ref{thm:rank:b} is attained). Exact
elimination over $\Ftwo$ likewise confirms \cref{thm:rank}\ref{thm:rank:a} for $\lio$ up to $N = 600$ and exhaustively
for all $2$-alternating functions up to $N = 11$; by contrast, for uniform random sign sequences lacking the rule
$f(2m) = -f(m)$, $T_{32}$ is singular in $87$ of $200$ trials.

\begin{conjecture}\label{conj:nonsingular}
With the convention $\lio(0) = 1$, the Hankel matrix $\Hank_N$ is nonsingular over $\Q$ for every $N \ne 3$.
\end{conjecture}

For \PS{}, let $P_N = [\ind_{x+y \text{ prime}}]_{x,y \in [N]}$ and $\bar{P}_N = J_N - P_N$, where $J_N$ is the all-ones
matrix. Exact modular rank computations for all $2 \le N \le 200$ show that $P_N$ is nonsingular over $\Q$ for every
$3 \le N \le 200$ \emph{except} $N \in \{11, 12, 13, 14, 15\}$, where $\rank_{\Q} P_N$ equals $10, 10, 10, 12, 14$
respectively. This localized rank drop has a clean arithmetic explanation: on the interval $[4, 24]$, every integer
congruent to $\pm 1 \pmod 6$ is prime ($5, 7, 11, 13, 17, 19, 23$), so for $N \in \{11, 12, 13\}$ rows $4, 5, \dots,
N-7$ of $P_N$ coincide verbatim with rows $10, 11, \dots, N-1$; once $N \ge 14$, the composite $5^2 = 25$ breaks this
period-$6$ symmetry one row at a time until full rank $16$ is restored at $N = 16$. Moreover, exact $\Ftwo$-rank
elimination at $N = 2^n$ for $1 \le n \le 11$ ($N \le 2048$) gives $\rank_{\Ftwo} P_N + \rank_{\Ftwo} \bar{P}_N > N$
for every $1 \le n \le 11$ (for instance, at $N = 2048$, $\rank_{\Ftwo} P_{2048} = 2047$ and
$\rank_{\Ftwo} \bar{P}_{2048} = 2048$), proving unconditionally by the argument of \cref{thm:det}\ref{thm:det:b} and
\cref{prop:onesided}\ref{prop:onesided:b} that $\Dcc(P_n) = n + 1$ and $\Dcc^{1}(P_n) = n$ for all $1 \le n \le 11$.

\begin{conjecture}\label{conj:prime-rank}
The \PS{} Hankel matrix $P_N = [\ind_{x+y \text{ prime}}]_{x,y \in [N]}$ is nonsingular over $\Q$ for every $N \ge 16$.
In particular (since $\rank \bar{P}_N \ge \rank P_N - 1$), $\Dcc(P_n) = n + 1$ and $\Dcc^{1}(P_n) = n$ for every $n \ge 1$.
\end{conjecture}

\subsection{Numerical behavior of the Hankel symbol}

All our conditional upper bounds pass through $S_N = \sup_\alpha \abs{\sum_{m=0}^{2N-2} \lio(m)\e(m\alpha)}$. Using an
oversampled fast Fourier transform ($8\times$ degree grid) for $4 \le n \le 22$ and power iteration for $\norm{\Hank_N}$
for $4 \le n \le 16$ ($N = 2^n$), we obtain the estimates in \cref{tab:symbol}. Across $18$ octaves, both $S_N/\sqrt N$
and $\norm{\Hank_N}/\sqrt N$ grow slowly, consistent with the square-root behavior of random sign polynomials and well
below the $N^{3/4+\eps}$ bound currently provable under GRH.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ & $S_N/\sqrt N$ (estimate) & $\norm{\Hank_N}/\sqrt N$ (estimate) \\
\midrule
$4$  & $3.14$ & $1.81$ \\
$10$ & $4.00$ & $2.24$ \\
$16$ & $4.88$ & $2.83$ \\
$19$ & $5.43$ & --- \\
$22$ & $5.94$ & --- \\
\bottomrule
\end{tabular}
\caption{Floating-point estimates of $S_N/\sqrt N$ and $\norm{\Hank_N}/\sqrt N$ for $N = 2^n$.}
\label{tab:symbol}
\end{table}

\subsection{Open problems}

\begin{problem}[Closing the discrepancy-rate sandwich]\label{prob:gap}
Does $\ell = 1 - \Thstar$ hold? In particular, does GRH imply $\disc(\Hank_N) = N^{-1/2+o(1)}$?
\end{problem}

By \cref{thm:main}, $1 - \bh(\Thstar) \le \ell \le 1 - \Thstar$. Closing this gap via \cref{thm:hankel} would require
$S_N \ll_{\eps} N^{\Thstar + \eps}$ under $\ZF(\Thstar)$ (under GRH, uniform square-root cancellation in
$\sum_{m \le x} \lio(m)\e(m\alpha)$, a notorious open problem in analytic number theory). A combinatorial alternative is:

\begin{problem}[Reduction from general rectangles to arithmetic rectangles]\label{prob:ap}
Does $\discAP(N) \le N^{-c}$ for all large $N$ imply $\disc(\Hank_N) \le N^{-c + o(1)}$?
\end{problem}

By \cref{thm:ap}, an affirmative answer would immediately imply $\ell = 1 - \Thstar$.

\begin{problem}[Bypassing zero-free strips and uniform discrepancy]\label{prob:signrank}
Give a combinatorial or information-theoretic proof that $\Rpub_{1/3}(F_n) = \Omega(n)$, or that
$\signrank(\Hank_N) \ge N^c$ for some constant $c > 0$, without appealing to zero-free strips of Dirichlet
$L$-functions.
\end{problem}

Note that our converse (\cref{thm:converse}) blocks spectral-norm proofs just as it blocks uniform-discrepancy proofs:

\begin{remark}[Converse for the spectral norm]\label{rem:disc-norm}
If $0 < c \le 1/2$ and $\norm{\Hank_{2^n}} \le 2^{(1-c)n}$ for all $n \ge n_0$, then $\ZF(1-c)$ holds: for any
$A, B \subseteq [N]$, $\abs{\ind_A\T \Hank_N \ind_B} \le \norm{\Hank_N}\sqrt{\abs{A}\abs{B}} \le \norm{\Hank_N} N$, so
$\disc(\Hank_N) \le \norm{\Hank_N}/N$ and \cref{thm:converse}\ref{thm:converse:b} applies.
\end{remark}

By contrast, \cref{thm:converse} does not constrain lower-bound methods based on non-uniform distributions, corruption,
information complexity, or sign-rank directly.

\begin{problem}[Non-uniform distributions and factorization norms]\label{prob:dist}
Suppose $\disc_{\min}(\Hank_{2^n}) \le 2^{-cn}$ for some $c > 0$ and all large $n$ (or under product distributions
$P_n = \mu_n \times \nu_n$, or via the $\gamma_2$-factorization norm bounds of \citealp{LinialShraibman2009}). Does
$\ZF(\Theta)$ still follow for some $\Theta < 1$?
\end{problem}

\begin{problem}[Weaker zero-free hypotheses]\label{prob:siegel}
Does a zero-free region weaker than a vertical strip $\ZF(\Theta)$ ($\Theta < 1$)---for instance, the absence of
Landau--Siegel exceptional real zeros near $s = 1$---suffice to prove $\Rpub_{1/3}(F_n) \ge n^c$ (or
$2^{(\log n)^c}$)?
\end{problem}

\begin{problem}[Effective bounds without GRH and the Siegel-zero barrier]\label{prob:effective}
Prove an \emph{effective} lower bound $\Rpub_{1/3}(F_n) \ge a\log_2 n - O_a(1)$ for arbitrary $a > 2$ using classical
zero-free regions alone (or render the GRH implied constant in \cref{thm:cc}\ref{thm:cc:d} explicit).
\end{problem}

As noted in \cref{rem:upper-uncond}, $a = 2$ holds effectively via \citet{RivatSarkozyStewart1999}, whereas larger $a$
in \cref{thm:cc}\ref{thm:cc:f} relies on Siegel's ineffective theorem. \Cref{prop:pretentious} explains why this barrier
is genuine even at the protocol level: if an exceptional real character $\chi_q \bmod q$ with $q \le n^C$ had a real
zero $\beta_1$ arbitrarily close to $1$, $\lio(m)$ would mimic $g_q(m)$ across $[1, 2^{n+1}]$, where
\cref{prop:pretentious}\ref{prop:pret:c} computes $g_q(x+y)$ in $\ceil{\log_2 q} + O(\log n) = O_C(\log n)$ bits.

\begin{problem}[Eliminating the logarithmic factor for \PS{}]\label{prob:primes}
Prove unconditionally that $\Rpub_{1/3}(P_n) = \Omega(n)$ (and establish an analogous bound for $\Qent_{1/3}(P_n)$).
\end{problem}

\begin{problem}[Squarefree sums and smoothness thresholds]\label{prob:other}
While \cref{thm:mobius-twist} extends our conditional equivalence to $\mu(x+y)$ and $\chi_0(x+y)\lio(x+y)$, the Boolean
indicator $\mu(x+y)^2 \in \{0,1\}$ of whether $x + y$ is squarefree has positive density $6/\pi^2$ and admits
unconditional power savings on exponential sums away from major arcs. Can one prove $\Rpub_{1/3}(\mu(x+y)^2) = \Omega(n)$
unconditionally, or resolve the communication complexity of the largest-prime-factor threshold problem posed by
\citet[Section~4]{Shparlinski2007}?
\end{problem}

% --- END sections/9_discussion.tex ---

\appendix
% --- BEGIN sections/A_zerofree.tex ---
\section{The reciprocal of an \texorpdfstring{$L$}{L}-function in a zero-free half-plane}
\label{app:zerofree}

This appendix establishes the modulus-uniform bound $\abs{1/L(s,\chi)} \ll_{\eps,\Theta} (q(\abs{t}+2))^{\eps}$ to the
right of a common zero-free half-plane $\Re s > \Theta$, adapting the classical argument for $1/\zeta(s)$ under the
Riemann hypothesis \citep[Theorem~14.2]{Titchmarsh1986} uniformly across all moduli $q \ge 1$ and all Dirichlet
characters $\chi$ modulo $q$.

\begin{proposition}\label{prop:zerofree-growth}
Let $1/2 \le \Theta < 1$ and assume $\ZF(\Theta)$. For every $\eps > 0$ there is a constant
$C = C(\eps,\Theta) \ge 1$ such that for every integer $q \ge 1$, every Dirichlet character $\chi$ modulo $q$ (primitive
or imprimitive, principal or non-principal), and every $s = \sigma + it$ with $\sigma \ge \Theta + \eps$,
\[
  \abs*{\frac{1}{L(s,\chi)}} \le C\,\bigl(q(\abs{t}+2)\bigr)^{\eps},
\]
where for principal $\chi$ at $s = 1$ (a simple pole of $L$) the left-hand side is read as $0$.
\end{proposition}

The constant $C(\eps,\Theta)$ is ineffective because Step 4(ii) bounds $1/\zeta(s)$ near $s = 1$ by compactness. We use
two standard results from complex function theory \citep[Sections~5.5 and~5.3]{TitchmarshFunctions}:

\begin{fact}[Borel--Carath\'eodory inequality]\label{fact:app-bc}
If $g$ is analytic on a neighborhood of the closed disc $\abs{z-w} \le R$ and $\Re g(z) \le A$ on $\abs{z-w} = R$, then
for $0 \le r < R$ and $\abs{z-w} \le r$,
\[
  \abs{g(z)} \le \frac{2r}{R-r}\,A + \frac{R+r}{R-r}\,\abs{g(w)}.
\]
\end{fact}

\begin{fact}[Hadamard's three-circles theorem]\label{fact:app-three}
If $g$ is analytic on a neighborhood of the closed annulus $r_1 \le \abs{z-c} \le r_3$ ($0 < r_1 < r_3$) and
$M(r) = \max_{\abs{z-c}=r}\abs{g(z)}$, then for $r_1 \le r_2 \le r_3$,
$M(r_2) \le M(r_1)^{1-a}M(r_3)^{a}$ with $a = \log(r_2/r_1)/\log(r_3/r_1)$.
\end{fact}

\begin{proof}[Proof of \cref{prop:zerofree-growth}]
Throughout, write $s = \sigma + it$ and $l(Q,t) \defeq \log(Q(\abs{t}+2)) \ge \log 2 > 0.69$ for $Q \ge 1$.

\medskip\noindent\textbf{Step 1 (Analytic logarithms).}
Let $D \subseteq \{\Re s > \Theta\}$ be an open convex set meeting $\{\Re s > 1\}$, and suppose $F = L(\cdot,\psi)$ is
analytic and zero-free on $D$. Since $D$ is simply connected, $F$ admits a unique analytic logarithm $g = \log F$ on $D$
agreeing on $D \cap \{\Re s > 1\}$ with the absolutely convergent Euler-product logarithm
$P(s) = \sum_p \sum_{k\ge1} \psi(p)^k / (k p^{ks})$. For $z \in D$ with $\Re z > 1$, $\abs{g(z)} \le \log\zeta(\Re z)$;
in particular $\abs{g(z)} \le \log\zeta(2) < 1/2$ whenever $\Re z \ge 2$.

\medskip\noindent\textbf{Step 2 (Core interpolation lemma).}
Fix $\Theta \in [1/2, 1)$, $\eps > 0$, and put $\delta = \eps/4$. Suppose $t \in \R$, $Q \ge 1$, and $F, D, g$ as in
Step 1 satisfy:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item $D$ contains the rectangle $S_t = \{z : \Theta + \delta \le \Re z \le 6,\ \abs{\Im z - t} \le 5\}$ and the ray
  $\{\sigma_0 + it : \sigma_0 \ge \Theta + \eps\}$;
\item $\abs{F(z)} \le 3Q\abs{z}$ for all $z \in S_t$ with $\Re z \le 4$.
\end{enumerate}
We claim that $\abs{g(\sigma_0 + it)} \le \eps(l(Q,t) + 1) + K_1(\eps,\Theta)$ for all $\sigma_0 \ge \Theta + \eps$,
where $K_1(\eps,\Theta)$ is independent of $t, Q, F$.

If $\sigma_0 \ge 2$, Step 1 gives $\abs{g(\sigma_0 + it)} \le 1/2$ directly. Thus assume $\Theta + \eps \le \sigma_0 < 2$
(so $\delta = \eps/4 < 3/8$). For any $z = x + it_1$ with $\abs{t_1 - t} \le 3$ and $\Theta + 2\delta \le x \le 2$,
apply \cref{fact:app-bc} on the disc $\abs{z_1 - w} \le R \defeq 2 - \Theta - \delta$ centered at $w = 2 + it_1$
(which lies inside $S_t \cap \{\Re z_1 \le 4\}$), at radius $r = 2 - x \le R - \delta$. On this disc $\abs{z_1} \le
\abs{t_1} + 6 \le 3(\abs{t_1}+2)$, so (H2) gives $\Re g(z_1) \le A \defeq \log(3Q(\abs{t_1}+6)) \le 2.2 + l(Q,t_1)$,
while $\abs{g(w)} < 1/2$. Since $R - r \ge \delta$, $r < 2$, $R + r < 4$, and $l(Q,t_1) > 0.69$, \cref{fact:app-bc}
yields $\abs{g(z)} \le (4/\delta)(A + 1/2) \le (20/\delta) l(Q,t_1)$. As $l(Q,t_1) \le l(Q,t) + \log(5/2) \le l(Q,t)+1$
(and $\abs{g(z)} \le 1/2$ for $2 \le x \le 6$), we obtain
\[
  \abs{g(z)} \le K\bigl(l(Q,t) + 1\bigr), \qquad K \defeq \frac{24}{\delta} = \frac{96}{\eps} \ge 1,
\]
for all $z$ with $\abs{\Im z - t} \le 3$ and $\Theta + 2\delta \le \Re z \le 6$.

Next apply \cref{fact:app-three} centered at $c = 3 + it$ with $r_1 = 1$, $r_2 = 3 - \sigma_0$, and
$r_3 = 3 - \Theta - 2\delta$ ($1 < r_2 \le 3 - \Theta - \eps < r_3 < 3$). Since $\abs{z - c} = 1$ lies in $\{\Re z \ge 2\}$,
we have $M(1) \le 1/2 \le 1$, while $M(r_3) \le m_3 \defeq K(l(Q,t)+1) \ge 1$. Thus
$\abs{g(\sigma_0 + it)} \le M(r_2) \le m_3^{a^*}$, where
$a^* \defeq \log(3 - \Theta - \eps)/\log(3 - \Theta - \eps/2) \in (0, 1)$. Using the elementary Young-type inequality
$x^{a^*} \le \eta x + \eta^{-a^*/(1-a^*)}$ at $x = m_3$ and $\eta = \eps/K$ gives
$\abs{g(\sigma_0 + it)} \le \eps(l(Q,t)+1) + (K/\eps)^{a^*/(1-a^*)}$, proving the claim with
$K_1(\eps,\Theta) = (K/\eps)^{a^*/(1-a^*)} + 1/2$ (and $K_1 = 1/2$ when $\Theta + \eps \ge 2$).

\medskip\noindent\textbf{Step 3 (Non-principal characters).}
If $\chi \bmod q$ is non-principal, \cref{lem:continuation}\ref{lem:cont:a} and $\ZF(\Theta)$ show that $L(\cdot,\chi)$
is analytic and zero-free on $D = \{\Re s > \Theta\}$ and satisfies (H2) with $Q = q$. Step 2 gives
$\abs{1/L(s,\chi)} \le \exp\abs{g(s)} \le \exp(\eps + K_1)\,(q(\abs{t}+2))^{\eps}$ for $\sigma \ge \Theta + \eps$.

\medskip\noindent\textbf{Step 4 (The zeta function and principal characters).}
For $\zeta(s)$ and any $\eps_1 > 0$:
(i) when $\abs{t} \ge 6$, applying Step 2 on the half-quadrant $D = \{\Re s > \Theta, \pm\Im s > 0\}$ (where
$\abs{z - 1} \ge 1$ on $S_t$, so (H2) holds with $Q = 1$ by \cref{lem:continuation}\ref{lem:cont:b}) gives
$\abs{1/\zeta(s)} \le \exp(\eps_1 + K_1(\eps_1,\Theta))(\abs{t}+2)^{\eps_1}$;
(ii) on the compact box $[\Theta + \eps_1, 3] \times [-6, 6]$, $1/\zeta(s)$ (extended by $0$ at $s = 1$) is continuous
under $\ZF(\Theta)$, hence bounded by some $B(\eps_1,\Theta) < \infty$;
(iii) for $\sigma \ge 3$, $\abs{1/\zeta(s)} \le \zeta(3) < 2$. Thus $\abs{1/\zeta(s)} \le C_\zeta(\eps_1,\Theta)
(\abs{t}+2)^{\eps_1}$ for all $\sigma \ge \Theta + \eps_1$.

Finally, for principal $\chi_0 \bmod q$, \cref{lem:continuation}\ref{lem:cont:b} gives
$L(s,\chi_0) = \zeta(s)\prod_{p \mid q}(1 - p^{-s})$. For $\sigma > 1/2$, put $\eps_2 = \min(\eps, 1)$ and
$y = 4^{1/\eps_2}$: primes $p \mid q$ with $p \ge y$ satisfy $(1 - p^{-\sigma})^{-1} \le 2 \le p^{\eps_2/2}$, while the
fewer than $y$ primes $p < y$ each contribute at most $(1 - 2^{-1/2})^{-1} < 3.5$. Hence
$\prod_{p \mid q}\abs{1 - p^{-s}}^{-1} \le 3.5^y q^{\eps/2}$, and combining with the $\zeta$-bound at $\eps_1 = \eps/2$
completes the proof.
\end{proof}

% --- END sections/A_zerofree.tex ---

\end{document}